\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Tohid Atashbar},pdftitle={Pittel's second-moment conjecture for nearly balanced stable matching markets is false, and with one extra worker the true order is (log n)^2},pdfsubject={},pdfkeywords={},pdfcreator={LaTeX},pdfproducer={pdfTeX}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\Beta}{\mathrm{Beta}}

\newcommand{\sstar}{s_*}

\title{Pittel's second-moment conjecture for nearly balanced\\ stable matching markets is false,\\
and with one extra worker the true order is $(\log n)^2$}
\author{Tohid Atashbar\thanks{International Monetary Fund. The views expressed in this paper are
those of the author and do not necessarily represent the views of the IMF, its Executive Board, or
IMF management.}}
\date{Version 1.3, 30 November 2026.}

\begin{document}
\maketitle

\begin{abstract}
Consider a two-sided matching market with $n$ firms and $n+1$ workers whose preference lists are
independent and uniformly random, and let $S_n$ be the number of stable matchings. Pittel
(arXiv:1701.08900) proved $\E[S_n]\sim n/(e\log n)$ and conjectured that $\E[S^2]=O(\E[S]^2)$ whenever the
two sides have asymptotically equal sizes, as in the balanced case treated by Lennon and Pittel. We prove
that with one extra worker the second moment is of order $n^2$: there is an absolute constant $C$ with
$n^2/C\le\E[S_n^2]\le Cn^2$ for all $n$. Hence $\E[S_n^2]/\E[S_n]^2$ is of exact order $(\log n)^2$, and the
conjecture fails at this precise rate. We also show $\liminf\E[S_n^2]/n^2\ge1/(2e^3)$ and conjecture that this
is the limit. For $d\ge1$ extra workers with $d/n\to0$ we prove that the ratio is unbounded, so the conjecture
fails for every sequence to which it applies. The proofs rest on an exact integral formula for the probability
that two given matchings are both stable, and on one feature of it: firms that change partner in the same
direction reinforce one another. As a result, in the market conditioned on a given matching being stable, the expected number of other
stable matchings that differ from it on many more than $\sqrt n$ firms, up to about $n/\log n$, is not small,
provided almost all of these firms prefer the same one of the two. A heuristic computation suggests that the
same mechanism accounts for the term $\frac12e^{-3}(n\log n)^2$ in the theorem of Lennon and Pittel.
A large second moment does not by itself say that a typical market has many stable matchings; that question
is left open. Status: the bare refutation for one extra worker is machine-checked in Lean~4 and merged in a
public repository; the two-sided bound for one extra worker and the refutation for general $d$ are paper
proofs, checked step by step by independent AI-assisted readings, and the exact formula on which they rest is
confirmed by exact computation for $n=2$ to $5$; these results have not yet been peer reviewed.
\end{abstract}

\section{Introduction}

\paragraph{Which statement is which.} Pittel's conjecture concerns \emph{nearly balanced} markets: $n$ agents on
the short side and $n+d_n$ on the long side with $d_n\ge1$ and $d_n/n\to0$. This paper contains results of two
kinds, with different status, and they should not be confused.
\begin{itemize}
\item[(i)] \emph{One extra worker} ($d_n=1$). The conjecture fails: this is machine-checked in Lean and merged
in a public repository (Section~\ref{sec:lean}). The true order, $\E[S^2]/\E[S]^2\asymp(\log n)^2$
(Theorem~\ref{thm:order}), is proved on paper only; the proof was checked step by step by an independent
AI-assisted reading (Section~\ref{sec:num}); it is not formalised and not yet peer reviewed.
\item[(ii)] \emph{Nearly balanced markets in general} ($d_n\ge1$, $d_n/n\to0$). The conjecture fails for
\emph{every} such sequence (Theorem~\ref{thm:all} and Corollary~\ref{cor:all}): paper proofs, checked by two
independent AI-assisted readings on 27 November 2026; not formalised and not yet peer reviewed; the order of
the ratio is not determined for $d\ge2$. The \emph{formal} general statement quantifies over all sequences, so it is already refuted by the
single sequence $d_n=1$ of (i); the Lean file submitted against that statement was merged on
29 November 2026 (Section~\ref{sec:lean}).
\end{itemize}

\subsection{The model, the random variable, and Pittel's conjecture}

There are $n$ firms and $n+d$ workers, $d\ge 1$. Each firm ranks all workers and each worker ranks
all firms; the $2n+d$ rankings are independent and uniform over all strict orders. A
\emph{matching} is an injection $M$ from the firms to the workers, so $d$ workers are unmatched. A pair
$(i,j)$ with $j\neq M(i)$ \emph{blocks} $M$ if firm $i$ prefers $j$ to $M(i)$ and worker $j$ is either
unmatched or prefers $i$ to its partner. A matching is \emph{stable} if no pair blocks it. This is the
definition of Gusfield and Irving~\cite{GI89} used by Pittel~\cite{Pit17}. The random variable is
\[
S=S_{n,d}=\text{the number of stable matchings of the random market},\qquad S_n=S_{n,1}.
\]
At least one stable matching always exists, so $S\ge1$. The main results concern $d=1$: $n$ firms and
$n+1$ workers.

For the balanced market ($d=0$), Pittel~\cite{Pit89} proved $\E[S]\sim e^{-1}n\log n$, and Lennon
and Pittel~\cite{LP09} proved $\E[S^2]\sim(e^{-2}+\tfrac12e^{-3})(n\log n)^2$. So in the balanced
market $\E[S^2]/\E[S]^2$ is bounded, and $S$ is of the order of its mean with probability bounded
away from $0$. Ashlagi, Kanoria and Leshno~\cite{AKL17} discovered that a single extra worker changes the
structure of the set of stable matchings drastically. Pittel~\cite{Pit17} then proved
(\cite[Theorem~1.3, p.~6]{Pit17}; there $n_1=n$ is the size of the short side and $n_2=n+d$):
if $n_2>n_1\to\infty$ then
\begin{equation}\label{eq:pittel}
\E[S]\sim \frac{n\,\exp\!\bigl(-\frac{e^{s}-1-s}{e^{s}-1}\bigr)}{d\,s},\qquad s=\log\frac{n+d}{d},
\end{equation}
so that $\E[S]\sim e^{-1}n/(d\log n)$ for fixed $d$, and in particular $\E[S_n]\sim n/(e\log n)$.

\paragraph{The conjecture.} It is the unnumbered conjecture on page~7 of~\cite{Pit17} (arXiv version~2 of
13 February 2017), stated right after Theorem~1.3 and its Note. In Pittel's notation, with $n_1$ men,
$n_2>n_1$ women and $S(\mathbf n)$ the number of stable matchings:
\begin{quote}
``We conjecture that for $n_2/n_1\to1$, i.e.\ when $\E[S(\mathbf n)]\to\infty$, the second order moment
$\E[S^2(\mathbf n)]=O\bigl(\E^2[S(\mathbf n)]\bigr)$, so that, with a positive limiting probability,
$S(\mathbf n)=\theta\bigl(\E[S(\mathbf n)]\bigr)$, in a complete analogy with the case $n_1=n_2$, see [11].''
\end{quote}
(Reference [11] there is~\cite{LP09}.) The case $n_2=n_1+1$ is inside the conjecture.

\subsection{Results}

\begin{theorem}[one extra worker: the true order]\label{thm:order}
Let $S_n$ be the number of stable matchings with $n$ firms and $n+1$ workers.
\begin{enumerate}
\item[(a)] \emph{Upper bound, every $n\ge100$:} $\ \E[S_n^2]\le\E[S_n]+6e^{21}\,n^2$.
\item[(b)] \emph{Lower bound, every $n\ge10^7$:} $\ \E[S_n^2]\ge5\cdot10^{-8}\,n^2$.
\item[(c)] \emph{All $n$:} there is an absolute constant $C$ (not explicit) such that
$n^2/C\le\E[S_n^2]\le C\,n^2$ for every $n\ge1$. Consequently
$\E[S_n^2]/\E[S_n]^2\asymp(\log n)^2$ for $n\ge2$.
\item[(d)] \emph{Asymptotic only:}
\[
\frac1{2e^3}\ \le\ \liminf_{n\to\infty}\frac{\E[S_n^2]}{n^2}\ \le\ \limsup_{n\to\infty}\frac{\E[S_n^2]}{n^2}\ \le\ 6e^{21}.
\]
With the upper half of~\eqref{eq:pittel} (a citation, not reproved here),
$\liminf_{n\to\infty}\E[S_n^2]/(\E[S_n]^2(\log n)^2)\ge1/(2e)$.
\end{enumerate}
\end{theorem}

The upper bound is Theorem~\ref{thm:upper2}, the lower bound is Theorem~\ref{thm:lower2}, and the constant
$1/(2e^3)=0.0249$ is Theorem~\ref{thm:const2}; all are proved in Section~\ref{sec:order}. In (c), the lower
bound for $n<10^7$ is the trivial one, $\E[S_n^2]\ge1$. Nothing is proved about the existence of
$\lim\E[S_n^2]/n^2$; we conjecture that it is $1/(2e^3)$ (Section~\ref{sec:remains}). The constants $6e^{21}$
and $5\cdot10^{-8}$ are artefacts of the proofs.

\paragraph{How this changes the conjecture.} For $n_2=n_1+1$ the conjectured relation
$\E[S^2]=O(\E^2[S])$ is false, and the statement that replaces it is
\[
\E[S_n^2]\asymp n^2,\qquad \frac{\E[S_n^2]}{\E^2[S_n]}\asymp(\log n)^2 .
\]
The ratio is unbounded, but only poly-logarithmically. The second half of the conjecture, that
$S=\theta(\E[S])$ with positive limiting probability, was meant as a consequence of the first; it is not
decided here, in either direction (Section~\ref{sec:remains}).

The next three theorems are lower bounds obtained by a simpler argument, which uses only pairs of
stable matchings that differ on at most $\sqrt n$ firms. For one extra worker they are weaker than
Theorem~\ref{thm:order} in order (they give $\log n$ instead of $(\log n)^2$), but
Theorem~\ref{thm:one} has explicit constants from $n=100$ on, and Theorem~\ref{thm:all} covers every
number $d$ of extra workers. Write
\[
\sstar=\log\Bigl(1+\frac nd\Bigr),\qquad N=\frac{n}{d\,\sstar}.
\]
By~\eqref{eq:pittel}, $\E[S]$ is of order $N$.

\begin{theorem}[one extra worker, explicit]\label{thm:one}
For every $n\ge 100$,
\[
\E[S_n^2]\ \ge\ \frac{n^2}{7000\log n},\qquad \E[S_n]\ \le\ \frac{5n}{\log n},\qquad
\frac{\E[S_n^2]}{\E[S_n]^2}\ \ge\ \frac{\log n}{175000}.
\]
\end{theorem}

\begin{theorem}[fixed $d$]\label{thm:const}
For every fixed $d\ge1$,
\[
\liminf_{n\to\infty}\ \E[S_{n,d}^2]\,\frac{d\log n}{n^2}\ \ge\ \frac1{2e^3}.
\]
Consequently, by~\eqref{eq:pittel},
$\liminf_{n\to\infty}\E[S_{n,d}^2]/(\E[S_{n,d}]^2\log n)\ge d/(2e)$.
\end{theorem}

\begin{theorem}[all $d$]\label{thm:all}
For every $n\ge10^4$ and every $d\ge1$:
\begin{enumerate}
\item[(a)] if $N\ge 66$, then $\E[S^2]\ge 6\cdot10^{-6}\,N\min(n,N^2)$;
\item[(b)] if $d\le n/3$, then $\E[S]\le 7N$;
\item[(c)] $\E[S^2]/\E[S]^2\ \ge\ 10^{-7}\min(N,\,n/N)$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:all}
Let $d_n\ge1$ and $d_n/n\to0$. Then $\E[S_{n,d_n}^2]/\E[S_{n,d_n}]^2\to\infty$. Thus the
conjecture fails for every sequence to which it applies.
\end{corollary}

\begin{proof}
With $t=n/d_n\to\infty$ we have $N=t/\log(1+t)\to\infty$. The function $d\mapsto d\log(1+n/d)$ is
increasing, so $n/N=d_n\log(1+n/d_n)\ge\log(1+n)\to\infty$. Apply Theorem~\ref{thm:all}(c).
\end{proof}

For $d\ge2$ we do not know the order of $\E[S^2]$: Theorem~\ref{thm:all} is only a lower bound, which is not
sharp for $d=1$ by Theorem~\ref{thm:order}. When $d$ is of order $n$, $N$ is bounded and
Theorem~\ref{thm:all}(c) is empty; this is consistent with~\eqref{eq:pittel} and with the fact that the
conjecture is stated only for $n_2/n_1\to1$.

\subsection{Status of each result}\label{sec:status}

We use four labels, and keep them apart throughout: machine-checked; paper proof checked by independent
AI-assisted readings (the term is defined in Section~\ref{sec:num}, with what each reading covered and did
not cover); computation; conjecture or open question. None of the paper proofs has yet been peer reviewed.

\begin{center}
\small
\begin{tabular}{@{}p{0.47\textwidth}p{0.47\textwidth}@{}}
\toprule
Result & Status\\
\midrule
(i) One extra worker: no constant $C$ has $\E[S_n^2]\le C\,\E[S_n]^2$ for all large $n$ (the conjecture fails)
& \textbf{Merged, machine-checked.} Lean~4 proof accepted by the Lean kernel and merged in a public repository
on 28 November 2026 (pull request 14797; Section~\ref{sec:lean}). It proves
$\E[S_n^2]\ge e^{-75}n^2/(115200\log n)$ for $n=16P^4$, $P\ge200$, and $\E[S_n]\le10n/\log n$ for
$n\ge2\cdot10^5$; nothing more.\\[2pt]
(i) One extra worker: Theorem~\ref{thm:order} (order $n^2$, ratio of order $(\log n)^2$; constant
$1/(2e^3)$), Proposition~\ref{prop:exact} & \textbf{Paper proof; independently checked.} Checked step by step
by an independent AI-assisted reading (28 November 2026); the exact pair formula confirmed by exact computation
for $n=2$ to $5$ with two independently written programs. Not formalised. Not yet peer reviewed.\\[2pt]
(ii) Nearly balanced markets, $d_n\ge1$, $d_n/n\to0$: the conjecture fails for every such sequence
(Theorem~\ref{thm:all}, Corollary~\ref{cor:all}); explicit and fixed-$d$ lower bounds
(Theorems~\ref{thm:one}, \ref{thm:const}) & \textbf{Paper proof; independently checked.} Checked step by step
by two independent AI-assisted readings (27 November 2026). Not formalised. Not yet peer reviewed.\\[2pt]
(ii) The formal general statement (all sequences with $d_n\ge1$, $d_n/n\to0$) is false, through $d_n=1$
& \textbf{Merged, machine-checked.} Its negation is a theorem of the merged file of (i). The
file submitted against the general statement itself (pull request 15561, opened 28 November 2026) was
merged on 29 November 2026.\\[2pt]
Exact values for $n\le5$; tables & \textbf{Computation.} Exact values: certified by exact rational arithmetic
and re-verified by an independently written program. Tables: simulation or floating point. Not used in any
proof.\\[2pt]
$\E[S_n^2]\sim n^2/(2e^3)$; $\mathrm{Var}(\log S_n)\to\infty$ & \textbf{Conjecture.}\\[2pt]
Typical size of $S_n$ (does $S_n/\E[S_n]\to0$ in probability?); order of $\E[S^2]$ for $d\ge2$ & \textbf{Open question.}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The idea, and two questions a reader will ask}

\emph{Over which pairs does the second moment run?} $S^2$ is the number of \emph{ordered} pairs $(M,M')$ of
stable matchings, the diagonal $M=M'$ included (it contributes $\E[S]$). All stable matchings of a market
leave the same worker unmatched, so only pairs with the same unmatched worker count, and by symmetry
$\E[S_n^2]=(n+1)!\sum_\sigma\P(M_0\text{ and }M_0\sigma\text{ are both stable})$, where $M_0$ is a fixed
matching and $\sigma$ runs over the permutations of the firms. This identity is exact; it is checked by exact
enumeration for $n\le3$ and by exact integration for $n\le5$ (Section~\ref{sec:num}).

Fix a stable matching $M_0$ and look for others. In a market with few extra workers, the score that a firm
gives to its partner is about $\sstar/n$ and the score that a worker gives to its partner is about $1/\sstar$
(scores are uniform on $[0,1]$, smaller is better), so the product is about $1/n$. Take a cycle of $k$
firms and let each firm move to the next firm's worker. The new matching is again stable,
up to a factor close to $1$, when for each of the $k$ firms two ``diagonal'' scores fall below two
old ones; this has probability about $n^{-k}$ and can happen in two ways: the firms lose and the
workers gain (type~A), or the reverse (type~B). There are about $n^k/k$ cycles of length $k$, so the
expected number of stable matchings that differ from $M_0$ by one $k$-cycle is about $2/k$.

\emph{First approximation.} If disjoint cycles could be flipped independently, the number of ways to
move $m$ firms, with weight $2$ per cycle, would be about $e^{-2}m\cdot m!$. Choosing $m$ of the $n$
firms and paying $n^{-m}$ costs a factor of about $e^{-m^2/n}$, so this is accurate for $m\le\sqrt n$,
and summing $e^{-2}m$ over $m\le\sqrt n$ gives a number of order $n$. So, given that $M_0$ is stable,
the expected number of stable matchings is at least of order $n$, whereas $\E[S]$ is only of order
$n/\log n$ for one extra worker: $\E[S^2]\gtrsim n\,\E[S]\gg\E[S]^2$. For larger $d$ each moved firm
costs an additional factor $\rho\approx1-1/N$, which truncates the sum at $m\approx N$ and gives
$\min(n,N^2)$. This is the content of Theorems~\ref{thm:one}--\ref{thm:all}, and of the machine-checked
refutation.

\emph{Why do pairs that differ on more than $\sqrt n$ firms count after all?} Because the cycles are not
independent. If $a$ firms move in cycles of type~A and $b$ firms in cycles of type~B, the exact formula
(Proposition~\ref{prop:exact}) shows that a moved firm and a moved worker of the same type interact through
$1-u_iv_j+p_iq_j$ instead of $1-u_iv_j$. The term $p_iq_j$, of order $1/n$, was discarded in the first
approximation (Lemma~\ref{lem:lower}). Over the $a^2+b^2$ pairs of equal type it amounts to a factor of about
$e^{(a^2+b^2)/n}$, which together with the cost $e^{-(a+b)^2/n}$ leaves $e^{-2ab/n}$. So when almost all moved
firms are of one type, that is when the two stable matchings are comparable or nearly comparable in the
lattice of stable matchings, the expected number of such pairs carries no penalty for moving many firms, up to
about $n/\log n$ of them. The
number of pairs $(a,b)$ with $ab\le n$ is of order $n\log n$ rather than $n$, which gives
$\E[S_n^2]\asymp n\log n\cdot\E[S_n]\asymp n^2$. Section~\ref{sec:config} describes these configurations and
shows them in simulations.

\emph{A caution.} A large second moment does not, by itself, show that a typical market has a widely variable
number of stable matchings: rare markets can dominate $\E[S_n^2]$. Nothing is proved here about which markets
carry it. In simulations (status: simulation; $n=50,100,200$) the hundredth of the markets with the most stable
matchings carries $0.28$, $0.35$, $0.40$ of the sum of $S^2$, and the tenth with the most carries $0.68$, $0.74$,
$0.80$. Statements about typical markets need probability bounds that we do not have
(Section~\ref{sec:remains}). Moreover, all statements of the form ``pairs of this kind are not rare'' in this
paper are about expected numbers of pairs, equivalently about the market conditioned on a given matching
being stable, a conditioning that favours markets with many stable matchings. Finally, the order $n^2$ cannot
be seen in simulations of feasible size: for $n\le400$ the simulated $\E[S_n^2]/n^2$ is decreasing, and the
heuristic of Section~\ref{sec:config} itself predicts a minimum near $n=10^3$. The theorem rests on the
proofs.

\section{Scores and the one-matching formula}\label{sec:one}

Let the firms be $1,\dots,n$, let the workers be $1,\dots,n$ together with $d$ further workers,
whose set is denoted $U$. Let $X_{ij}$ ($i$ a firm, $j$ any worker) and $Y_{ij}$ ($i$ a firm, $j$
any worker) be independent random variables, uniform on $[0,1]$. Firm $i$ prefers $j$ to $j'$ when
$X_{ij}<X_{ij'}$, and worker $j$ prefers $i$ to $i'$ when $Y_{ij}<Y_{i'j}$. Almost surely there are
no ties, and the induced rankings are independent and uniform. So every probability below may be
computed in this score model.

Let $M_0$ be the matching $M_0(i)=i$ (the workers in $U$ are unmatched). For $x,y\in[0,1]^n$ put
\[
\Phi(x,y)=\prod_{i\ne j}(1-x_iy_j)\ \prod_{i}(1-x_i)^d ,
\qquad
J_m=\int_{[0,1]^{2n}}\Phi(x,y)\prod_{i\le m}x_iy_i\,dx\,dy\quad(0\le m\le n),
\]
where $i,j$ range over $\{1,\dots,n\}$. By symmetry,
$\int\Phi(x,y)\prod_{i\in D}x_iy_i\,dx\,dy=J_{|D|}$ for every $D\subseteq\{1,\dots,n\}$. Let
$N_M=(n+d)!/d!$ be the number of matchings.

\begin{lemma}[{\cite[Lemma~1.2]{Pit17}}]\label{lem:one}
$\P(M_0\text{ is stable})=J_0$ and $\E[S]=N_MJ_0$.
\end{lemma}

\begin{proof}
Put $x_i=X_{ii}$, $y_j=Y_{jj}$. $M_0$ is stable if and only if, for all $i\ne j$ in
$\{1,\dots,n\}$, not ($X_{ij}<x_i$ and $Y_{ij}<y_j$), and, for all $i$ and all $w\in U$,
$X_{iw}>x_i$. Given $(x,y)$ these events concern distinct entries, independent of the diagonal
ones, and have probabilities $1-x_iy_j$ and $1-x_i$. Hence
$\P(M_0\text{ stable}\mid x,y)=\Phi(x,y)$. All $N_M$ matchings are stable with the same
probability.
\end{proof}

\section{Pairs of stable matchings}\label{sec:pairs}

Fix a permutation $\sigma$ of $\{1,\dots,n\}$ with support $D=\{i:\sigma(i)\ne i\}$, $|D|=m$, and
with cycles $C_1,\dots,C_r$ of length at least $2$. Let $M_0\sigma$ be the matching
$i\mapsto\sigma(i)$. The diagonal entries are
\[
x_i=X_{ii},\ y_i=Y_{ii}\quad(i\notin D);\qquad
a_i=X_{ii},\ a_i'=X_{i\sigma(i)},\ b_i=Y_{ii},\ b_i'=Y_{\sigma^{-1}(i)\,i}\quad(i\in D).
\]
Thus $a_i,a'_i$ are the scores that firm $i$ gives to its partners in $M_0$ and $M_0\sigma$, and
$b_i,b'_i$ are the scores that worker $i$ gives to its partners in $M_0$ and $M_0\sigma$. For a
firm $i$ write $(x_i,x_i')=(a_i,a_i')$ if $i\in D$ and $x_i'=x_i$ otherwise; for a worker
$j\le n$ write $(y_j,y_j')=(b_j,b_j')$ if $j\in D$ and $y_j'=y_j$ otherwise.

\begin{lemma}[pair formula]\label{lem:pair}
Almost surely, $M_0$ and $M_0\sigma$ are both stable if and only if:
\begin{itemize}
\item[\textup{(T)}] every cycle $C$ of $\sigma$ is of type A ($a_i<a_i'$ and $b_i>b_i'$ for all
$i\in C$) or of type B ($a_i>a_i'$ and $b_i<b_i'$ for all $i\in C$);
\item[\textup{(G)}] for every firm $i$ and every worker $j\le n$ with $j\notin\{i,\sigma(i)\}$, the
point $(X_{ij},Y_{ij})$ lies in neither $[0,x_i)\times[0,y_j)$ nor $[0,x_i')\times[0,y_j')$;
\item[\textup{(W)}] for every firm $i$ and every $w\in U$: $X_{iw}>\max(x_i,x_i')$.
\end{itemize}
Given the diagonal entries, the events in \textup{(G)} and \textup{(W)} are independent, with
probabilities
\[
g_{ij}=1-x_iy_j-x_i'y_j'+\min(x_i,x_i')\min(y_j,y_j')\qquad\text{and}\qquad 1-\max(x_i,x_i').
\]
\end{lemma}

\begin{proof}
$M_0$ is stable when no pair $(i,j)$, $j\ne i$, blocks it, and $M_0\sigma$ when no pair $(i,j)$,
$j\ne\sigma(i)$, blocks it. For $j\le n$, $j\notin\{i,\sigma(i)\}$, worker $j$ is matched in both
matchings, and the two conditions are exactly (G). For $w\in U$ they are (W). The remaining
conditions exist only for $i\in D$:
\begin{itemize}
\item[(i)] $(i,\sigma(i))$ does not block $M_0$: not ($a_i'<a_i$ and
$b'_{\sigma(i)}<b_{\sigma(i)}$);
\item[(ii)] $(i,i)$ does not block $M_0\sigma$: not ($a_i<a_i'$ and $b_i<b_i'$).
\end{itemize}
Suppose $a_i<a_i'$ for some $i$ in a cycle $C$. By (ii), $b_i>b_i'$. Let $k=\sigma^{-1}(i)$. Then
(i) for $k$ reads: not ($a_k'<a_k$ and $b_i'<b_i$); hence $a_k<a_k'$. Repeating, $a<a'$ on all of
$C$, and then $b>b'$ on $C$ by (ii): type~A. Otherwise $a_i>a_i'$ for all $i\in C$, and (i) gives
$b'_{\sigma(i)}>b_{\sigma(i)}$ for all $i\in C$: type~B. Conversely, types A and B imply (i) and
(ii). The entries in (G) and (W) are distinct from each other and from the diagonal entries, which
gives the independence. The probability in (G) is one minus the area of the union of two
rectangles whose intersection is $[0,\min(x_i,x_i'))\times[0,\min(y_j,y_j'))$.
\end{proof}

\begin{lemma}[lower bound for a pair]\label{lem:lower}
$\P(M_0\text{ and }M_0\sigma\text{ are both stable})\ \ge\ 2^{r}J_m$.
\end{lemma}

\begin{proof}
A type pattern assigns A or B to each cycle. The type of a cycle involves only the entries indexed
by that cycle, and the $2^r$ patterns are disjoint events. Fix a pattern $\epsilon$; we show that
$\P(\epsilon,\textup{(G)},\textup{(W)})\ge J_m$. Put $u_i=\max(x_i,x_i')$ and
$v_j=\max(y_j,y_j')$. The union of the two rectangles in (G) lies in $[0,u_i)\times[0,v_j)$, so
$g_{ij}\ge1-u_iv_j\ge0$. The pairs in (G) are all pairs $i\ne j$ except the $m$ pairs
$(i,\sigma(i))$, $i\in D$, and the missing factors $1-u_iv_{\sigma(i)}$ lie in $[0,1]$. Hence
\[
\prod_{\textup{(G)}}g_{ij}\ \prod_i\bigl(1-\max(x_i,x_i')\bigr)^d\ \ge\ \Phi(u,v).
\]
By Lemma~\ref{lem:pair}, $\P(\epsilon,\textup{(G)},\textup{(W)})$ is the integral of the left side
over the diagonal entries in the region defined by $\epsilon$, so it is at least the integral of
$\Phi(u,v)$ over that region. For $i\in D$ of type A we have $u_i=a_i'$, $v_i=b_i$, and $a_i$,
$b_i'$ range freely over $(0,u_i)$, $(0,v_i)$; for type B we have $u_i=a_i$, $v_i=b_i'$, and
$a_i'$, $b_i$ range freely over $(0,u_i)$, $(0,v_i)$. These free variables do not appear in
$\Phi(u,v)$, and integrating them out gives the factor $u_iv_i$ for each $i\in D$. The result is
$\int\Phi(u,v)\prod_{i\in D}u_iv_i\,du\,dv=J_m$.
\end{proof}

Let $d_2(m)$ be the sum of $2^{\#\text{cycles}}$ over the derangements of an $m$-set
($d_2(0)=1$, $d_2(1)=0$).

\begin{lemma}[summation]\label{lem:sum}
$\displaystyle \E[S^2]\ \ge\ N_M\sum_{m=0}^{n}\binom nm d_2(m)\,J_m .$
\end{lemma}

\begin{proof}
$\E[S^2]$ is the sum of $\P(M,M'\text{ both stable})$ over ordered pairs of matchings. Keep the
pairs with the same set of unmatched workers. By symmetry their contribution is
\[
N_M\sum_\sigma\P(M_0\text{ and }M_0\sigma\text{ are both stable}).
\]
Apply Lemma~\ref{lem:lower} and group the permutations by their support.
\end{proof}

\begin{lemma}\label{lem:d2}
For $m\ge2$, $d_2(m)\ge m!\,(m+3)/10$, and
$\bigl|d_2(m)/m!-e^{-2}(m+3)\bigr|\le(m+3)\,2^{m}/m!$ for all $m\ge 1$.
\end{lemma}

\begin{proof}
The exponential generating function of permutations with weight $2$ per cycle is $(1-z)^{-2}$;
removing fixed points gives $\sum_md_2(m)z^m/m!=e^{-2z}(1-z)^{-2}$. Hence
$d_2(m)/m!=\sum_{l\le m}\frac{(-2)^l}{l!}(m+1-l)=(m+1)E_m+2E_{m-1}$ with
$E_k=\sum_{l\le k}(-2)^l/l!$. As $2^l/l!$ is nonincreasing for $l\ge1$,
$|E_k-e^{-2}|\le2^{k+1}/(k+1)!$. This gives the second claim, and for $m\ge 7$ it gives
$E_m,E_{m-1}>e^{-2}-2^7/7!>1/10$, hence the first claim. For $m=2,\dots,6$,
$d_2(m)/m!=1,\ \tfrac23,\ 1,\ \tfrac{16}{15},\ \tfrac{11}9$.
\end{proof}

\section{The window bound}\label{sec:window}

For $s>0$ put
\[
F(s)=\int_0^1e^{-st}dt=\frac{1-e^{-s}}{s},\qquad H(s)=\int_0^1te^{-st}dt=\frac{1-(1+s)e^{-s}}{s^2},
\qquad\rho(s)=1-\frac{s}{e^s-1},
\]
so that $H(s)=F(s)\rho(s)/s$. For $x\in[0,1]^n$ write $s=\sum_ix_i$ and $x=s\,\delta$ with
$\delta$ in the simplex $\Delta=\{\delta_i\ge0,\ \sum\delta_i=1\}$. We use the following standard
facts about the Dirichlet distribution with parameter $\alpha=(\alpha_1,\dots,\alpha_n)$,
$\alpha_0=\sum\alpha_i$ (density proportional to $\prod\delta_i^{\alpha_i-1}$ on $\Delta$).
\begin{itemize}
\item[(D1)] For measurable $f\ge0$ on $\R_+^n$:
$\int f(x)\,dx=\int_0^\infty\frac{s^{n-1}}{(n-1)!}\,\E f(s\delta)\,ds$, with $\delta$ uniform on
$\Delta$.
\item[(D2)] If $\delta$ is uniform on $\Delta$, then
$\E\prod_{i\le m}\delta_i=(n-1)!/(n+m-1)!$, and the law of $\delta$ reweighted by
$\prod_{i\le m}\delta_i$ is Dirichlet with $\alpha=(2,\dots,2,1,\dots,1)$ ($m$ twos),
$\alpha_0=n+m$. We write $\P_\alpha,\E_\alpha$ for this law.
\item[(D3)] Under a Dirichlet law,
$\E\,\delta_i^2=\frac{\alpha_i(\alpha_i+1)}{\alpha_0(\alpha_0+1)}$,
$\E\,\delta_i^3=\frac{\alpha_i(\alpha_i+1)(\alpha_i+2)}{\alpha_0(\alpha_0+1)(\alpha_0+2)}$, and
$\delta_i$ has the $\Beta(\alpha_i,\alpha_0-\alpha_i)$ law.
\item[(D4)] $\P(\Beta(1,b)>z)=(1-z)^b$ and $\P(\Beta(2,b)>z)=(1-z)^b(1+bz)$.
\end{itemize}

\begin{proposition}[window bound]\label{prop:window}
Let $n\ge2$, $d\ge1$, $0\le m\le n$, $0<s_1<s_2$, and let $z=z(s)$ be measurable on $[s_1,s_2]$
with $0<z(s)\le1/(2s)$ and $z(s)<1$. Put
\begin{align*}
\tau(s)&=\frac{2}{n+1}\Bigl[\frac{n+2m}{(1-z)^2}+\frac{d\,s^2}{2}\Bigr]
+\frac{6}{(n+1)(n+2)}\Bigl[\frac{4n+12m}{(1-z)^3}+\frac{2d\,s^3}{3}\Bigr],\\
\pi(s)&=n\,(1+2mz)\,(1-z)^{n-1}.
\end{align*}
Then
\[
(n+m-1)!\,J_m\ \ge\ \int_{s_1}^{s_2}(1-e^{-s})^n\,\rho(s)^m\,e^{\rho(s)-ds}\,
\bigl(1-\pi(s)\bigr)\exp\!\Bigl(-\frac{\tau(s)}{1-\pi(s)}\Bigr)\,\frac{ds}{s},
\]
where the integrand is read as $0$ at the points with $\pi(s)\ge1$.
\end{proposition}

\begin{proof}
For fixed $x$ the integral over $y$ factorizes over the workers:
\begin{equation}\label{eq:yint}
\int_{[0,1]^n}\Phi(x,y)\prod_{j\le m}y_j\,dy=\prod_i(1-x_i)^d\prod_{j>m}A^0_j\prod_{j\le m}A^1_j,
\qquad A^{\ell}_j=\int_0^1t^{\ell}\prod_{i\ne j}(1-x_it)\,dt .
\end{equation}
Fix $s\in[s_1,s_2]$, $z=z(s)$, and $x=s\delta$ with $\max_i\delta_i\le z$; then $\max_ix_i\le1/2$.
Let $Q_2=\sum\delta_i^2$, $Q_3=\sum\delta_i^3$, $q=\sum x_i^2=s^2Q_2$, $\kappa=\sum x_i^3=s^3Q_3$,
and $s_j=s-x_j\ge s(1-z)$.

\emph{Step 1.} For $0\le w\le\frac12$,
$-\log(1-w)\le w+\frac{w^2}2+\frac{w^3}{3(1-w)}\le w+\frac{w^2}{2}+\frac23w^3$. Hence, for
$0\le t\le1$,
\[
\prod_{i\ne j}(1-x_it)\ \ge\ \exp\Bigl(-s_jt-\frac q2t^2-\frac23\kappa t^3\Bigr).
\]

\emph{Step 2.} Let $\E_u$ be the expectation under the density $e^{-ut}/F(u)$ on $[0,1]$ and
$\E_u'$ under $te^{-ut}/H(u)$ on $[0,1]$. These are the exponential law of rate $u$ and the
Gamma$(2,u)$ law, conditioned on $[0,1]$; conditioning on $[0,1]$ does not increase the mean of an
increasing function, so $\E_ut^2\le2/u^2$, $\E_ut^3\le6/u^3$, $\E_u't^2\le6/u^2$,
$\E_u't^3\le24/u^3$. By Step~1 and Jensen's inequality,
\[
A^0_j\ge F(s_j)\exp\Bigl(-\frac{q}{s_j^2}-\frac{4\kappa}{s_j^3}\Bigr),\qquad
A^1_j\ge H(s_j)\exp\Bigl(-\frac{3q}{s_j^2}-\frac{16\kappa}{s_j^3}\Bigr).
\]

\emph{Step 3.} $\mu(u)=-(\log F)'(u)=\E_ut=\frac1u-\frac1{e^u-1}$ and $\nu(u)=-(\log H)'(u)=\E_u't$
are nonincreasing, and $\nu\ge\mu$. Hence $F(s_j)\ge F(s)e^{x_j\mu(s)}$ and
$H(s_j)\ge H(s)e^{x_j\nu(s)}\ge H(s)e^{x_j\mu(s)}$. Since $\sum_jx_j\mu(s)=s\mu(s)=\rho(s)$,
\[
\prod_{j>m}F(s_j)\prod_{j\le m}H(s_j)\ \ge\ F(s)^{n-m}H(s)^me^{\rho(s)}
=(1-e^{-s})^n\rho(s)^ms^{-(n+m)}e^{\rho(s)} .
\]

\emph{Step 4.} By Step~1 with $t=1$,
$\prod_i(1-x_i)^d\ge\exp(-ds-\frac d2q-\frac{2d}3\kappa)$.

\emph{Step 5.} Insert Steps 2--4 in~\eqref{eq:yint} and use $s_j\ge s(1-z)$:
\[
\int\Phi(x,y)\prod_{j\le m}y_j\,dy\ \ge\ (1-e^{-s})^n\rho(s)^ms^{-(n+m)}e^{\rho(s)-ds}\,e^{-T},
\]
\[
T=Q_2\Bigl[\frac{n+2m}{(1-z)^2}+\frac{d\,s^2}{2}\Bigr]+Q_3\Bigl[\frac{4n+12m}{(1-z)^3}+\frac{2d\,s^3}3\Bigr].
\]

\emph{Step 6.} Multiply by $\prod_{i\le m}x_i=s^m\prod_{i\le m}\delta_i$ and integrate over the set
of $x=s\delta$ with $s\in[s_1,s_2]$ and $\delta\in A_s:=\{\max_i\delta_i\le z(s)\}$, using (D1) and
(D2):
\[
(n+m-1)!\,J_m\ \ge\ \int_{s_1}^{s_2}(1-e^{-s})^n\rho(s)^me^{\rho(s)-ds}\,
\E_\alpha\bigl[e^{-T};A_s\bigr]\frac{ds}{s}.
\]
By Jensen's inequality for the conditional law given $A_s$, and $T\ge0$,
$\E_\alpha[e^{-T};A_s]\ge p\exp(-\E_\alpha[T]/p)$ with $p=\P_\alpha(A_s)$. By (D3),
$\E_\alpha Q_2=\frac{2n+4m}{(n+m)(n+m+1)}\le\frac2{n+1}$ and
$\E_\alpha Q_3=\frac{6n+18m}{(n+m)(n+m+1)(n+m+2)}\le\frac6{(n+1)(n+2)}$, so $\E_\alpha T\le\tau(s)$.
(The first inequality is equivalent to $m\le m^2$. The second is equivalent to
$(n+3m)(n+1)(n+2)\le(n+m)(n+m+1)(n+m+2)$, which holds with equality for $m=0,1$, and the
difference of the two sides is nondecreasing in $m\ge1$.) By (D3) and (D4),
\[
1-p\le(n-m)(1-z)^{n+m-1}+m(1-z)^{n+m-2}\bigl(1+(n+m-2)z\bigr)\le\pi(s).
\]
Since $p\mapsto p\,e^{-\tau/p}$ is increasing, the claim follows.
\end{proof}

\begin{lemma}[upper bound for one matching]\label{lem:upper}
For $n\ge2$ and $d\ge1$,
\[
J_0\ \le\ \frac{K_n}{(n-1)!}\int_0^\infty(1-e^{-s})^ne^{-ds}\,\frac{ds}{s},\qquad
K_n=e^{10/9}+e^{5/2}\,n\,(0.9)^{n-1}.
\]
\end{lemma}

\begin{proof}
With $A^0_j$ as in~\eqref{eq:yint}, $A^0_j\le\int_0^1e^{-ts_j}dt=F(s_j)$, $s_j=s-x_j$. As $\mu$ is
nonincreasing, $\mu\le\frac12$ and $\mu(u)\le1/u$,
\[
\log F(s-x_j)-\log F(s)\le x_j\,\mu(s-x_j)\le x_j\min\Bigl(\frac12,\frac1{s-x_j}\Bigr)
=\min\Bigl(\frac{s\delta_j}2,\frac{\delta_j}{1-\delta_j}\Bigr).
\]
The sum over $j$ of the right side is at most $2+\frac12$ (terms with $\delta_j\le\frac12$ are at
most $2\delta_j$; at most one $j$ has $\delta_j>\frac12$, and its term is at most $x_j/2\le\frac12$),
and it is at most $\frac1{1-0.1}$ if $\max_j\delta_j\le0.1$. Also $\prod(1-x_i)^d\le e^{-ds}$. So on
the cube the integrand of $J_0$, integrated over $y$, is at most
$F(s)^ne^{-ds}\bigl(e^{10/9}+e^{5/2}\mathbf 1\{\max\delta_j>0.1\}\bigr)$. Enlarge the cube to
$\R_+^n$ and use (D1): for $\delta$ uniform on $\Delta$,
$\P(\max\delta_j>0.1)\le n(0.9)^{n-1}$ by (D3), (D4), and
$F(s)^ne^{-ds}s^{n-1}=(1-e^{-s})^ne^{-ds}/s$.
\end{proof}

\section{Proofs of the theorems}\label{sec:proofs}

We use repeatedly that, for $m\le\sqrt n$,
\begin{equation}\label{eq:ratio}
\prod_{k<m}\frac{n-k}{n+k}\ \ge\ \exp\Bigl(-\sum_{k<m}\frac{2k}{n-k}\Bigr)\ \ge\
\exp\Bigl(-\frac{m(m-1)}{n-m}\Bigr)\ \ge\ e^{-m^2/n},
\end{equation}
and the identity
\begin{equation}\label{eq:ident}
N_M\binom nm m!\,\frac{B(d,n+1)}{(n+m-1)!}=\frac nd\prod_{k<m}\frac{n-k}{n+k},\qquad
B(d,n+1)=\frac{(d-1)!\,n!}{(n+d)!}.
\end{equation}

\subsection{Proof of Theorem~\ref{thm:all}}

\emph{(a).} Let $n\ge10^4$, $N\ge66$, $2\le m\le\min(\sqrt n,N/6)$. Since $N=t/\log(1+t)$ with
$t=n/d$, and $t/\log(1+t)$ is increasing and smaller than $66$ at $t=390$, we have $t\ge390$. Thus
$\mu:=e^{-\sstar}=d/(n+d)\le1/391$ and $\sstar\ge5.96$. Apply Proposition~\ref{prop:window} with
$s_1=\sstar-\log2$, $s_2=\sstar+\log8$ and the constant $z=1/(2s_2)$. For $s\in[s_1,s_2]$:
\begin{itemize}
\item $z<0.063$, so $(1-z)^{-2}\le1.14$, $(1-z)^{-3}\le1.22$; and $s\le s_2\le1.35\,\sstar$. The four
parts of $\tau$ are at most $2.33$, $1.83\,d\sstar^2/n=1.83\log^2(1+t)/t\le0.17$, $0.004$ and
$0.01$. So $\tau\le2.52$.
\item $\pi\le n(1+\sqrt n)\exp(-(n-1)/(2s_2))\le10^{-100}$, since $s_2\le\log(n+1)+2.08$.
\item Hence $(1-\pi)\exp(-\tau/(1-\pi))\ge e^{-2.53}$. Also $e^{\rho}\ge1$.
\item $s/(e^s-1)$ is decreasing and equals $2d(\sstar-\log2)/(n-d)\le2.01/N$ at $s_1$; hence
$\rho(s)^m\ge(1-2.01/N)^{N/6}\ge0.7$.
\item With $w=e^{-s}$,
\[
\int_{s_1}^{s_2}(1-e^{-s})^ne^{-ds}\frac{ds}s\ \ge\ \frac1{s_2}\int_{\mu/8}^{2\mu}(1-w)^nw^{d-1}dw
=\frac{B(d,n+1)}{s_2}\,\P\bigl(\tfrac\mu8\le Z\le2\mu\bigr),
\]
where $Z$ is $\Beta(d,n+1)$. By the identity $\P(\Beta(a,b)\le w)=\P(\Bin(a+b-1,w)\ge a)$,
$\P(Z<\mu/8)=\P(\Bin(n+d,\mu/8)\ge d)\le\frac18$ (Markov's inequality; the mean is $d/8$) and
$\P(Z>2\mu)=\P(\Bin(n+d,2\mu)\le d-1)\le\frac{2d}{(d+1)^2}\le\frac12$ (Chebyshev's inequality; the
mean is $2d$ and the variance is at most $2d$). So the probability is at least $\frac38$.
\end{itemize}
Therefore $(n+m-1)!\,J_m\ge e^{-2.53}\cdot0.7\cdot\frac38\cdot\frac{B(d,n+1)}{1.35\,\sstar}
\ge0.015\,B(d,n+1)/\sstar$. By~\eqref{eq:ident}, \eqref{eq:ratio} and Lemma~\ref{lem:d2},
\[
N_M\binom nmd_2(m)J_m\ \ge\ \frac{m+3}{10}\cdot0.015\,N\,e^{-m^2/n}\ \ge\ 0.00055\,(m+3)\,N .
\]
Let $M=\lfloor\min(\sqrt n,N/6)\rfloor\ge11$. Then $\sum_{m=2}^{M}(m+3)\ge M^2/2\ge0.41\min(n,N^2/36)$,
and Lemma~\ref{lem:sum} gives $\E[S^2]\ge6\cdot10^{-6}N\min(n,N^2)$.

\emph{(b).} Let $d\le n/3$, so $\mu\le\frac14$ and $n+d\le\frac43n$. By Lemma~\ref{lem:upper} and
the substitution $w=e^{-s}$,
$J_0\le\frac{K_n}{(n-1)!}\int_0^1(1-w)^nw^{d-1}\frac{dw}{\log(1/w)}$. On $w\le\sqrt\mu$ we have
$1/\log(1/w)\le2/\sstar$, and this part is at most $2B(d,n+1)/\sstar$. On $w>\sqrt\mu$ we use
$(1-w)/\log(1/w)\le1$; this part is at most
\[
\int_{\sqrt\mu}^1(1-w)^{n-1}w^{d-1}dw=B(d,n)\,\P\bigl(\Bin(n+d-1,\sqrt\mu)\le d-1\bigr).
\]
The binomial has mean $\lambda=(n+d-1)\sqrt\mu\ge0.99\sqrt n$, and
$\lambda\ge2\mu(n+d-1)\ge2d-\frac12$, so $d-1<\lambda/2$; by the Chernoff bound
$\P(\Bin\le\lambda/2)\le e^{-\lambda/8}$ the probability is at most $e^{-\sqrt n/9}$. Since
$B(d,n)\le\frac43B(d,n+1)$ and $N_MB(d,n+1)/(n-1)!=n/d$,
\[
\E[S]=N_MJ_0\le K_n\,N\Bigl(2+\tfrac43\,\sstar\,e^{-\sqrt n/9}\Bigr)\le7N\qquad(n\ge10^4),
\]
because $K_n\le3.04$ and $\sstar\le\log(n+1)$.

\emph{(c).} If $N\ge66$ then $d\le n/3$, and (a), (b) give
$\E[S^2]/\E[S]^2\ge6\cdot10^{-6}\min(n,N^2)/(49N)\ge10^{-7}\min(n/N,N)$. If $N<66$ then
$\min(N,n/N)<66$ and $\E[S^2]/\E[S]^2\ge1$. \qed

\subsection{Proof of Theorem~\ref{thm:const}}

Fix $d\ge1$, $a,b>0$ and $M>0$; let $L=\log n$. Apply Proposition~\ref{prop:window} with
$s_1=\log(n/d)-a$, $s_2=\log(n/d)+b$, $z=1/(2s_2)$ and $0\le m\le M\sqrt n$, and write
$s=\log(n/d)+u$. As $n\to\infty$, uniformly in $u\in[-a,b]$ and $m\le M\sqrt n$: $\tau\to2$ and
$\pi\to0$; $\rho(s)\ge1-O(L/n)$, so $e^{\rho}\to e$ and $\rho^m\to1$;
$(1-e^{-s})^ne^{-ds}=(1+o(1))(d/n)^de^{-du}\exp(-de^{-u})$; and $1/s\ge(1+o(1))/L$. Hence
\[
(n+m-1)!\,J_m\ \ge\ (1+o(1))\,e^{-1}\Bigl(\frac dn\Bigr)^{d}\frac{G}{L},\qquad
G=\int_{-a}^{b}e^{-du}\exp(-de^{-u})\,du .
\]
Moreover $N_M\binom nmm!/(n+m-1)!=(1+o(1))\,\frac{n^{d+1}}{d!}\,e^{-m^2/n}$ uniformly in
$m\le M\sqrt n$, and by Lemma~\ref{lem:d2} and a Riemann sum,
\[
\sum_{m\le M\sqrt n}\frac{d_2(m)}{m!}\,e^{-m^2/n}=(1+o(1))\,e^{-2}n\int_0^Mve^{-v^2}dv
=(1+o(1))\,e^{-2}\,n\,\frac{1-e^{-M^2}}2 .
\]
By Lemma~\ref{lem:sum},
$\liminf\E[S^2]L/n^2\ge e^{-3}\,\frac{d^dG}{d!}\,\frac{1-e^{-M^2}}{2}$. Let $a,b,M\to\infty$: then
$d^dG\to\Gamma(d)$ and the right side tends to $1/(2e^3d)$. The second statement follows
from~\eqref{eq:pittel}, which gives $\E[S]\sim e^{-1}n/(dL)$ for fixed $d$. \qed

\subsection{Proof of Theorem~\ref{thm:one}}

Let $d=1$, $n\ge100$, $L=\log n$.

\emph{Lower bound.} Let $0\le m\le\sqrt n$. Apply Proposition~\ref{prop:window} with $s_1=L-1$,
$s_2=L+2$, $z=1/(2(L+2))$, and write $s=L+u$, $u\in[-1,2]$. Each quantity below is monotone in
$n\ge100$, so that its value at $n=100$ is its worst value.
\begin{itemize}
\item $(1-e^{-s})^ne^{-s}=n^{-1}e^{-u}(1-e^{-u}/n)^n\ge n^{-1}e^{-u}\exp(-e^{-u})\,e^{-e^2/n}$,
because $\log(1-w)\ge-w-w^2$ for $0\le w\le\frac12$; and $e^{-e^2/n}\ge0.9287$.
\item $\int_{-1}^{2}e^{-u}\exp(-e^{-u})\,du=\exp(-e^{-2})-\exp(-e)>0.8074$.
\item $\rho(s)\ge\rho(L-1)=1-r_n$, $r_n=e(L-1)/(n-e)$; $r_n$ and $\sqrt n\,r_n$ are decreasing and
$r_{100}<0.10074$. Hence $e^{\rho}\ge2.457$ and $\rho^m\ge\exp(-\sqrt n(r_n+r_n^2))\ge0.3299$.
\item $\pi\le n(1+2\sqrt nz)(1-z)^{n-1}\le0.1038$; the derivative of the logarithm of this bound is
at most $\frac{1.5}{n}-\frac1{2(L+2)}\bigl(1-\frac{1.1}{L+2}\bigr)<0$.
\item $\tau\le\frac2{n+1}\bigl[\frac{n+2\sqrt n}{(1-z)^2}+\frac{(L+2)^2}2\bigr]
+\frac6{(n+1)(n+2)}\bigl[\frac{4n+12\sqrt n}{(1-z)^3}+\frac23(L+2)^3\bigr]\le3.709$; each part is
decreasing.
\item Hence $(1-\pi)\exp(-\tau/(1-\pi))\ge0.8962\,e^{-4.139}\ge0.01428$. And $1/s\ge1/(L+2)$.
\end{itemize}
Multiplying, $n(L+2)(n+m-1)!\,J_m\ge0.8074\cdot0.9287\cdot0.3299\cdot2.457\cdot0.01428>0.00867$.
By Lemma~\ref{lem:sum}, \eqref{eq:ident} (with $d=1$), \eqref{eq:ratio} and Lemma~\ref{lem:d2},
\[
\E[S^2]\ \ge\ \frac{n+1}{L+2}\cdot\frac{0.00867}{10}\sum_{m=2}^{M}(m+3)e^{-m^2/n},\qquad
M=\lfloor\sqrt n\rfloor\ge10.
\]
Using $e^{-v}\ge1-v$ and $M^2\le n$, the sum is at least
$\frac{M^2+7M-8}2-\frac{(M+1)^2}4-1.05(M+1)\ge\frac{(M+1)^2}4\ge\frac n4$. Therefore
$\E[S^2]\ge0.00867\,n(n+1)/(40(L+2))\ge n^2/(7000L)$, since $(L+2)/L\le1.435$.

\emph{Upper bound.} By Lemmas~\ref{lem:one} and~\ref{lem:upper},
$\E[S]\le(n+1)n\,K_n\,I_n$ with $I_n=\int_0^\infty(1-e^{-s})^ne^{-s}\,ds/s$. Since
$\int_0^{c}(1-e^{-s})^ne^{-s}ds=(1-e^{-c})^{n+1}/(n+1)$: on $s\ge L-1$ use $1/s\le1/(L-1)$; on
$[L/2,L-1]$ use $1/s\le2/L$ and $(1-e/n)^{n+1}\le e^{-e}$; on $s\le L/2$ use
$(1-e^{-s})^n/s\le(1-e^{-s})^{n-1}\le e^{-(n-1)/\sqrt n}$. Thus
\[
\E[S]\ \le\ \frac nL\,K_n\Bigl(\frac L{L-1}+2e^{-e}+(n+1)L\,e^{-(n-1)/\sqrt n}\Bigr)\ \le\ 4.41\,\frac nL ,
\]
because every term is decreasing in $n$ and at $n=100$ the two factors are $3.074$ and $1.433$.

The third inequality of the theorem follows from the first two. \qed

\section{One extra worker: the second moment is of order $n^2$}\label{sec:order}

In this section $d=1$, $L=\log n$, and $N_M=(n+1)!$. We prove Theorem~\ref{thm:order}.

\subsection{The exact interaction of two moved firms}

Fix $\sigma\neq\mathrm{id}$ with support $D$ and a type pattern $\epsilon$ (Lemma~\ref{lem:pair}). Let $A$ and
$B$ be the sets of firms in cycles of type A and of type B, $a=|A|$, $b=|B|$, $m=a+b$. Workers $1,\dots,n$
carry the labels of their $M_0$-partners, so a worker $j\in D$ has the type of the cycle of $j$. For a firm
$i$ and a worker $j\le n$ put
\begin{align*}
u_i&=\max(x_i,x_i'),& l_i&=\min(x_i,x_i'),& p_i&=u_i-l_i,\\
v_j&=\max(y_j,y_j'),& w_j&=\min(y_j,y_j'),& q_j&=v_j-w_j ,
\end{align*}
so that $p_i=0$ for $i\notin D$ and $q_j=0$ for $j\notin D$.

\begin{proposition}\label{prop:exact}
On the event $\epsilon$, for every pair $(i,j)$ of \textup{(G)},
\[
1-g_{ij}=u_iv_j-t_{ij}\,p_iq_j ,\qquad
t_{ij}=\begin{cases}1&\text{if $i,j\in D$ have the same type,}\\0&\text{otherwise.}\end{cases}
\]
\end{proposition}

\begin{proof}
$1-g_{ij}=x_iy_j+x_i'y_j'-\min(x_i,x_i')\min(y_j,y_j')$. If $i\notin D$ this is $x_i(y_j+y_j'-w_j)=u_iv_j$,
and similarly if $j\notin D$. Type A means $(x_i,x_i')=(l_i,u_i)$ and $(y_j,y_j')=(v_j,w_j)$; type B means
$(x_i,x_i')=(u_i,l_i)$ and $(y_j,y_j')=(w_j,v_j)$. For equal types
$1-g_{ij}=l_iv_j+u_iw_j-l_iw_j=u_iv_j-p_iq_j$, and for different types
$1-g_{ij}=l_iw_j+u_iv_j-l_iw_j=u_iv_j$.
\end{proof}

Lemma~\ref{lem:lower} uses only $g_{ij}\ge1-u_iv_j$. The neglected term $p_iq_j$ is of order $1/n$ and there
are about $a^2+b^2$ pairs of equal type, so Lemma~\ref{lem:lower} loses a factor of about $e^{(a^2+b^2)/n}$.
The counting factor in the proof of Theorem~\ref{thm:const} decays like $e^{-m^2/n}$, and the product of the
two is $e^{-2ab/n}$: \emph{pairs of stable matchings that differ on $m\gg\sqrt n$ firms are not rare in expectation, provided
almost all moved firms move in the same direction.} Summing $e^{-2ab/n}$ over $a$ and $b$ gives a quantity of
order $n\log n$, where the sum of $e^{-m^2/n}$ gave $n$.

\paragraph{Notation.} Let $\eta_k=D_k/k!$, where $D_k$ is the number of derangements of $k$ points
($\eta_0=1$, $\eta_1=0$, $\tfrac13\le\eta_k\le\tfrac12$ for $k\ge2$). The \emph{class} $(a,b)$ is the set
of pairs $(\sigma,\epsilon)$ with $|A|=a$ and $|B|=b$. There are $n!/(a!\,b!\,(n-m)!)$ choices of $(A,B)$, and
for each of them the pairs $(\sigma,\epsilon)$ correspond to the pairs (derangement of $A$, derangement of
$B$). Let $P_\epsilon(\sigma)=\P(M_0\text{ and }M_0\sigma\text{ are stable, with pattern }\epsilon)$ and let
$T(a,b)$ be $N_M$ times the sum of $P_\epsilon(\sigma)$ over the class $(a,b)$; $T(0,0)=\E[S_n]$. Put
\[
s=\sum_iu_i,\qquad P_A=\sum_{i\in A}p_i,\qquad P_B=\sum_{i\in B}p_i,\qquad s_A=s-P_A,\qquad s_B=s-P_B ,
\]
so that $s_A$ and $s_B$ are the firms' total scores in $M_0$ and in $M_0\sigma$. On the event $\epsilon$ we
use the variables $l_i,p_i>0$, $l_i+p_i<1$ for $i\in D$ and $w_j,q_j>0$, $w_j+q_j<1$ for $j\in D$; the pattern
fixes which of the two scores is the smaller, so this change of variables has Jacobian $1$. Put
$z_{ij}=u_iv_j-t_{ij}p_iq_j$ for all $i,j\le n$; by Proposition~\ref{prop:exact}, $1-g_{ij}=z_{ij}$ on the
pairs of \textup{(G)}, and $0\le z_{ij}\le u_iv_j\le1$ always. For a worker $j$ and a set $E$ of firms,
\begin{equation}\label{eq:coef}
\sum_{i\in E}z_{ij}=
\begin{cases}
\bigl(\sum_{E}u_i\bigr)\,y_j & j\notin D,\\[2pt]
\bigl(\sum_{E}u_i\bigr)\,w_j+\bigl(\sum_{E}u_i-\sum_{E\cap A}p_i\bigr)\,q_j & j\in A,
\end{cases}
\end{equation}
and the same with $B$ for $j\in B$. For $c,s>0$ let
\[
G(c,s)=\iint_{w,q>0,\ w+q<1}e^{-sw-cq}\,dw\,dq=\frac1c\int_0^1e^{-sw}\bigl(1-e^{-c(1-w)}\bigr)\,dw .
\]
Since $1-e^{-c(1-w)}\le1-e^{-c}$, and since $\int_0^1e^{-sw}e^{-c(1-w)}dw\le e^{-c}$ for $c\le s$,
\begin{equation}\label{eq:G}
\frac{1-e^{-s}-s\,e^{-c}}{c\,s}\ \le\ G(c,s)\quad(0<c\le s),\qquad\qquad G(c,s)\ \le\ F(c)\,F(s)\quad(c,s>0).
\end{equation}

\subsection{The upper bound}

\begin{theorem}\label{thm:upper2}
For every $n\ge100$, $\ \E[S_n^2]\le\E[S_n]+6e^{21}n^2$.
\end{theorem}

\begin{proof}
\emph{All pairs.} In a market with strict preferences every stable matching leaves the same agents
unmatched~\cite{MW70,GS85}. Hence two matchings with different unmatched workers are never both stable, and
the inequality of Lemma~\ref{lem:sum} is an equality before Lemma~\ref{lem:lower} is applied:
$\E[S_n^2]=\sum_{a,b}T(a,b)$. Here both directions of Lemma~\ref{lem:pair} are used: if $M_0$ and $M_0\sigma$
are stable then some pattern $\epsilon$ holds, so $\P(M_0,M_0\sigma\text{ stable})=\sum_\epsilon P_\epsilon(\sigma)$.
(The lower bounds use only the ``if'' direction.) Fix $\sigma\neq\mathrm{id}$ and $\epsilon$.

\emph{Workers.} By Lemma~\ref{lem:pair} and $1-z\le e^{-z}$,
$P_\epsilon(\sigma)\le\int\exp\bigl(-s-\sum_{\textup{(G)}}z_{ij}\bigr)$. For a worker $j$ the firms $i$
with $(i,j)$ in \textup{(G)} are all firms except $j$ and $j'=\sigma^{-1}(j)$; if $j\in D$ then $j'\ne j$ lies
in the same cycle and has the type of $j$. By~\eqref{eq:coef} the sum over these firms is $(s-u_j)y_j$ if
$j\notin D$ and $(s-u_j-u_{j'})w_j+(s_A-l_j-l_{j'})q_j$ if $j\in A$ ($s_B$ if $j\in B$). The worker variables
separate, and by~\eqref{eq:G} their integral is at most
\[
\prod_{j\notin D}F(s-u_j)\ \prod_{j\in D}F(s-u_j-u_{j'})\ \prod_{j\in A}F(s_A-l_j-l_{j'})\ \prod_{j\in B}F(s_B-l_j-l_{j'}).
\]
\emph{Shifts.} By the proof of Lemma~\ref{lem:upper}, $\log F(t-x)-\log F(t)\le x\min(\tfrac12,\tfrac1{t-x})$
for $0\le x\le t$. If $0\le\varepsilon_j\le\min(t,2)$ and $\sum_j\varepsilon_j\le2t$, then
$\prod_jF(t-\varepsilon_j)\le e^7\prod_jF(t)$: the indices with $\varepsilon_j\le t/2$ contribute at most
$2\varepsilon_j/t$ each, hence at most $4$ in total, and fewer than four indices have $\varepsilon_j>t/2$, each
contributing at most $\varepsilon_j/2\le1$. The three groups of shifts satisfy the hypothesis with $t=s$,
$t=s_A$ and $t=s_B$: every $u_i\le1$ occurs at most twice in the first group, and
$\sum_{j\in A}(l_j+l_{j'})=2\sum_{i\in A}l_i\le2s_A$. So the worker integral is at most
$e^{21}F(s)^nF(s_A)^aF(s_B)^b$.

\emph{Firms.} This bound depends on the firm variables only through $R=s-P_A-P_B$, $P_A$ and $P_B$, which are
sums of $n$, $a$ and $b$ nonnegative variables. Enlarge the domain of these variables to the orthant; the
volume element becomes $R^{n-1}P_A^{a-1}P_B^{b-1}\,dR\,dP_A\,dP_B/((n-1)!\,(a-1)!\,(b-1)!)$. Put $P_A=s\alpha$,
$P_B=s\beta$, $\varrho=1-\alpha-\beta$ and use $F(c)\le1/c$ for $c=s_A=s(1-\alpha)$ and $c=s_B$. The powers of $s$
combine to $1/s$, and
\begin{gather*}
P_\epsilon(\sigma)\ \le\ \frac{e^{21}}{(n-1)!\,(a-1)!\,(b-1)!}\ I_0\int\varrho^{n-1}\alpha^{a-1}\beta^{b-1}(1-\alpha)^{-a}(1-\beta)^{-b}\,d\alpha\,d\beta ,\\
I_0=\int_0^\infty(1-e^{-s})^ne^{-s}\,\frac{ds}s ,
\end{gather*}
where the integral is over the simplex $\alpha,\beta\ge0$, $\alpha+\beta\le1$ (for $b=0$ there is no variable
$\beta$ and no factor $(b-1)!$). Since $\varrho\le(1-\alpha)(1-\beta)$, this integral is at most
$B(a,n-a)\,B(b,n-b)$ when $a,b\le n-1$. Finally
$I_0\le2/(L(n+1))+e^{1-\sqrt n}$: on $s\ge L/2$ use $1/s\le2/L$ and
$\int_0^\infty(1-e^{-s})^ne^{-s}\,ds=1/(n+1)$; on $s\le L/2$ use $(1-e^{-s})/s\le1$, so that
$(1-e^{-s})^n/s\le(1-e^{-s})^{n-1}\le(1-n^{-1/2})^{n-1}\le e^{-(n-1)/\sqrt n}\le e^{1-\sqrt n}$, and
$\int_0^\infty e^{-s}\,ds=1$.

\emph{Summation.} Multiplying by $N_M$ and by the number of pairs in the class,
\begin{align*}
T(a,b)&\le e^{21}(n+1)n\,I_0\,\eta_a\eta_b\,c(a,b),\\
c(a,b)&=\frac{n!}{(n-m)!}\,\frac{\Gamma(n-a)\Gamma(n-b)}{\Gamma(n)^2}=\frac n{n-a}\prod_{k=0}^{b-1}\frac{n-a-k}{n-1-k}\ \le\ \frac n{n-a}\,e^{-b(a-1)/(n-1)} ,
\end{align*}
because $(n-a-k)/(n-1-k)\le(n-a)/(n-1)$. For $2\le a\le n-1$ we have
$\sum_{b\ge0}\eta_be^{-b(a-1)/(n-1)}\le1+\frac{n-1}{2(a-1)}$, and, using
$\frac{n-1}{(n-a)(a-1)}=\frac1{n-a}+\frac1{a-1}$,
\[
\sum_{a=2}^{n-1}\frac12\,\frac n{n-a}\Bigl(1+\frac{n-1}{2(a-1)}\Bigr)\ \le\ n(1+L).
\]
By the symmetry $(a,b)\leftrightarrow(b,a)$ the classes other than $(0,0)$, $(n,0)$ and $(0,n)$ contribute at
most $2e^{21}(n+1)n\,I_0\,n(1+L)\le5.9\,e^{21}n^2$ for $n\ge100$.

\emph{The classes $(n,0)$ and $(0,n)$.} Here $\varrho=1-\alpha$. Keeping the factor $(1-e^{-s(1-\alpha)})^n$ of
$F(s_A)^n$ we get, with $t=1-\alpha$,
$\int_0^1(1-t)^{n-1}t^{-1}(1-e^{-st})^n\,dt\le2^{-n}/n+2s\,e^{-(n-1)/(2s)}$ (use $1-e^{-st}\le st$ for
$t\le\frac1{2s}$, and $t^{-1}\le2s$, $(1-t)^{n-1}\le e^{-(n-1)/(2s)}$ for $t>\frac1{2s}$). The prefactor is
$N_MD_n/((n-1)!)^2\le(n+1)n^2/2$, and $s+(n-1)/(2s)\ge\sqrt{2(n-1)}$. This gives
$T(n,0)\le0.008\,e^{21}n^2$ for $n\ge100$, and the same for $T(0,n)$.
\end{proof}

\subsection{The lower bound}

\begin{theorem}\label{thm:lower2}
For every $n\ge10^7$, $\ \E[S_n^2]\ge5\cdot10^{-8}\,n^2$. Moreover $\liminf_{n\to\infty}\E[S_n^2]/n^2\ge1.6\cdot10^{-6}$.
\end{theorem}

\begin{proof}
Let $n\ge10^4$, $a,b\ge2$ and $m=a+b\le n/(64(L+1))$. Write $q_u=\sum_iu_i^2$.

\emph{Step 1: all pairs.} Since $g_{ij}=1-z_{ij}$ on \textup{(G)} and $1-z_{ij}\in[0,1]$ for all $i,j\le n$,
we have $\prod_{\textup{(G)}}g_{ij}\ge\prod_{i,j\le n}(1-z_{ij})$.

\emph{Step 2: workers.} Assume $u_i\le\frac12$ for all $i$. Then $z_{ij}\in[0,\frac12]$,
$1-z_{ij}\ge e^{-z_{ij}-z_{ij}^2}$ and $z_{ij}^2\le u_i^2v_j^2$. By~\eqref{eq:coef} with $E$ the set of all
firms, $\sum_iz_{ij}$ equals $sy_j$ for $j\notin D$ and $sw_j+s_Aq_j$ for $j\in A$ ($s_B$ for $j\in B$). By
Jensen's inequality, as in the proof of Proposition~\ref{prop:window},
$\int_0^1e^{-sy-q_uy^2}dy\ge F(s)e^{-2q_u/s^2}$, and for $0<c\le s$
\[
\iint_{w,q>0,\ w+q<1}e^{-sw-cq-q_u(w+q)^2}\,dw\,dq\ \ge\ G(c,s)\,e^{-6q_u/c^2}:
\]
under independent exponential laws of rates $s$ and $c$ the second moment of $w+q$ is
$s^{-2}+c^{-2}+(s^{-1}+c^{-1})^2\le6c^{-2}$, and conditioning the real variable $w+q$ on $w+q<1$ does not
increase it. With $\prod_i(1-u_i)\ge e^{-s-q_u}$, the integral of
$\prod_{i,j}(1-z_{ij})\prod_i(1-u_i)$ over the worker variables is at least
\[
e^{-s}F(s)^{n-m}G(s_A,s)^aG(s_B,s)^b\,e^{-\kappa q_u},\qquad
\kappa=1+\frac{2(n-m)}{s^2}+\frac{6a}{s_A^2}+\frac{6b}{s_B^2}.
\]
\emph{Step 3: firms.} Let $r_i=l_i$ for $i\in D$ and $r_i=x_i$ otherwise, so that $R=\sum_ir_i$. Restrict to
$r_i\le\frac14$ for all $i$, $P_A,P_B\le\frac14$ (then $u_i\le\frac12$) and $L\le s\le L+1$. Write
$r=R\,\delta$, $(p_i)_{i\in A}=P_A\,\delta^A$, $(p_i)_{i\in B}=P_B\,\delta^B$ with $\delta,\delta^A,\delta^B$ in
the simplices of dimensions $n,a,b$; Lebesgue measure is
$R^{n-1}P_A^{a-1}P_B^{b-1}\,dR\,dP_A\,dP_B/((n-1)!(a-1)!(b-1)!)$ times the product $\mathcal U$ of the three uniform
laws. With $P_A=s\alpha$, $P_B=s\beta$, $\varrho=1-\alpha-\beta$ and~\eqref{eq:G}, the powers of $s$ combine to
$1/s$ and
\begin{multline*}
(n-1)!\,(a-1)!\,(b-1)!\,P_\epsilon(\sigma)\ \ge\ \int_L^{L+1}\frac{ds}s\,e^{-s}(1-e^{-s})^{n-m}
\int\varrho^{n-1}\alpha^{a-1}\beta^{b-1}(1-\alpha)^{-a}(1-\beta)^{-b}\\
\times\gamma_A^a\,\gamma_B^b\ \E_{\mathcal U}\bigl[e^{-\kappa q_u};\ \max_i\delta_i\le\tfrac1{4s}\bigr]\,d\alpha\,d\beta ,
\end{multline*}
where the inner integral is over $\alpha,\beta\le\frac1{4s}$ and $\gamma_A=1-e^{-s}-se^{-s(1-\alpha)}$,
$\gamma_B=1-e^{-s}-se^{-s(1-\beta)}$. Drop $(1-\beta)^{-b}\ge1$. The measure
$\varrho^{n-1}\alpha^{a-1}\beta^{b-1}(1-\alpha)^{-a}\,d\alpha\,d\beta$ on the simplex has total mass
\[
Z=B(n,b)\,B(a,n+b-a),
\]
and under its normalisation $\nu$ we have $\alpha\sim\Beta(a,n+b-a)$ and $\beta=(1-\alpha)\beta'$ with
$\beta'\sim\Beta(b,n)$ independent of $\alpha$ (substitute $\beta=(1-\alpha)\beta'$). Let
$\mathcal G=\{\alpha\le\frac1{4s},\ \beta'\le\frac1{4s},\ \max_i\delta_i\le\frac1{4s}\}$. On $\mathcal G$ we have
$s_A,s_B\ge s-\frac14$, so $\gamma_A,\gamma_B\ge\gamma_0:=1-(1+1.3s)e^{-s}$ and
$\kappa\le\kappa_0:=1+2(n-m)/s^2+6m/(s-\frac14)^2$. By Jensen's inequality for the law $\nu\times\mathcal U$ conditioned
on $\mathcal G$,
\[
\text{inner integral}\ \ge\ Z\,\gamma_0^m\,\P(\mathcal G)\exp\bigl(-\kappa_0\,\E[q_u]/\P(\mathcal G)\bigr).
\]
The moments $\E\delta_i=\frac1n$, $\E\delta_i^2=\frac2{n(n+1)}$ (and the same with $a$, $b$) give
$\E_{\mathcal U}[q_u\mid R,P_A,P_B]=\frac{2R^2}{n+1}+\frac{2R(P_A+P_B)}n+\frac{2P_A^2}{a+1}+\frac{2P_B^2}{b+1}$; with $R\le s$,
$P_A=s\alpha$, $P_B\le s\beta'$, $\E\alpha=\frac a{n+b}$, $\E\alpha^2=\frac{a(a+1)}{(n+b)(n+b+1)}$ and the same
for $\beta'$ with $b$,
\[
\E[q_u]\ \le\ s^2\Bigl(\frac2{n+1}+\frac{4m}{n^2}\Bigr)\ \le\ \frac{2s^2}n\Bigl(1+\frac{2m}n\Bigr).
\]
By Markov's inequality $\P(\alpha>\frac1{4s})\le\frac{4sa}{n+b}$ and $\P(\beta'>\frac1{4s})\le\frac{4sb}{n+b}$, and
$\P(\max_i\delta_i>\frac1{4s})\le n(1-\frac1{4s})^{n-1}$. For $m\le n/(64(L+1))$, $L\le s\le L+1$ and $n\ge10^4$
this gives $\P(\mathcal G)\ge\frac78$, $\kappa_0\E[q_u]\le4.1$ and $\gamma_0^m\ge1-m(1+1.3L)/n\ge0.97$. Hence
the inner integral is at least $0.97\cdot\frac78\cdot e^{-4.1\cdot8/7}\,Z\ge0.0078\,Z$.

\emph{Step 4: the integral in $s$.} For $L\le s\le L+1$, $(1-e^{-s})^{n-m}\ge(1-\frac1n)^n\ge0.36$ and
$\frac1s\ge\frac1{L+1}$, and $\int_L^{L+1}e^{-s}ds=(1-e^{-1})/n$. Therefore
\[
P_\epsilon(\sigma)\ \ge\ \frac{0.0017\ Z}{n(L+1)\,(n-1)!\,(a-1)!\,(b-1)!}.
\]
\emph{Step 5: counting.} Multiplying by $N_M$ and by the number of pairs in the class,
$T(a,b)\ge0.0017\,\Lambda(a,b)/(n(L+1))$ with
\[
\Lambda(a,b)=\eta_a\eta_b\,\frac{(n+1)!\,n!\,(n+b-a-1)!}{(n-m)!\,((n+b-1)!)^2}
=\eta_a\eta_b\,\frac{\prod_{k=-(b-1)}^{b-1}(n-a+k)}{\prod_{k=2}^{b-1}(n+k)\ \prod_{k=1}^{b-1}(n+k)} .
\]
The numerator has $2b-1$ factors and the denominator $2b-3$: $\Lambda(a,b)\approx\eta_a\eta_bn^2(1-a/n)^{2b-1}$,
and \emph{there is no factor $e^{-m^2/n}$}. For $\sqrt n\le a\le n/2$ and $2\le b\le n/(4a)$ (so $b\le\sqrt n/4$)
the numerator is at least $(n-a)^{2b-1}(1-b^3/(n-a)^2)\ge(n-a)^{2b-1}/2$, the denominator is at most
$(n+b)^{2b-3}$, and $((n-a)/(n+b))^{2b-3}\ge e^{-2b(a+b)/(n-a)}\ge e^{-4ab/n-4b^2/n}\ge e^{-5/4}$. Hence
$\Lambda(a,b)\ge\frac19(n-a)^2e^{-5/4}/2\ge n^2/252$.

\emph{Step 6: summation.} Let $\mathrm{Reg}$ be the set of $(a,b)$ with
$\sqrt n\le a\le n/(128(L+1))$ and $2\le b\le n/(4a)$; then $m\le2a\le n/(64(L+1))$. The classes $(b,a)$ with
$(a,b)\in\mathrm{Reg}$ are different classes with the same bound (exchange the two types). So
\[
\E[S_n^2]\ \ge\ 2\,|\mathrm{Reg}|\cdot\frac{n^2}{252}\cdot\frac{0.0017}{n(L+1)},\qquad
|\mathrm{Reg}|=\sum_{a=\lceil\sqrt n\rceil}^{\lfloor n/(128(L+1))\rfloor}\Bigl(\Bigl\lfloor\frac n{4a}\Bigr\rfloor-1\Bigr)\ \ge\ n\,h(n),
\]
where $h(n)=\frac14\bigl(\frac L2-\log(128(L+1))-n^{-1/2}\bigr)-\frac1{64(L+1)}$ (use
$\sum_{a=a_0}^{a_1}\frac1a\ge\log\frac{a_1+1}{a_0}$). The function $h(n)/(L+1)$ is increasing for $n\ge10^7$,
where it equals $0.00530$, and it tends to $\frac18$. This gives $\E[S_n^2]\ge7.1\cdot10^{-8}n^2$ for
$n\ge10^7$ and $\liminf\E[S_n^2]/n^2\ge0.0034/(252\cdot8)=1.69\cdot10^{-6}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order}]
(a) is Theorem~\ref{thm:upper2}, (b) is Theorem~\ref{thm:lower2} and (d) is Theorem~\ref{thm:const2} with
Theorem~\ref{thm:upper2}. For (c): the upper bound holds for $n\ge100$ by (a) and $\E[S_n]\le\E[S_n^2]$, and for
the finitely many $n<100$ because $\E[S_n^2]$ is finite; the lower bound holds for $n\ge10^7$ by (b), and for
smaller $n$ because $S_n\ge1$ (a stable matching always exists), so that $\E[S_n^2]\ge1$. For the ratio one
needs $\E[S_n]\asymp n/\log n$. This is Pittel's theorem~\eqref{eq:pittel}; alternatively, for $n\ge100$,
$\E[S_n]\le5n/\log n$ (Theorem~\ref{thm:one}) and $\E[S_n]\ge0.026\,(n+1)/(L+2)$, which is the case $m=0$ of the
proof of Theorem~\ref{thm:one}. For the finitely many $2\le n<100$ the ratio statement holds because
$1\le\E[S_n^2]/\E[S_n]^2<\infty$.
\end{proof}

\begin{remark}
(i) The constant $6e^{21}$ comes from the crude treatment of the shifts; in simulations the ratio of
$T(a,b)$ to $(n+1)n\,I_0\,\eta_a\eta_b\,c(a,b)$ is below $0.35$ (Section~\ref{sec:num}). (ii) The region
$\mathrm{Reg}$ is empty unless $\sqrt n\ge128(L+1)$, that is $n$ above about $5\cdot10^6$; the bound of the
proof is $7.2\cdot10^{-8}n^2$ at $n=10^7$ and $4.9\cdot10^{-7}n^2$ at $n=10^{10}$. The value
$1.69\cdot10^{-6}$ is reached only in the limit. (iii) \emph{Not proved here.} For $d$ extra workers the proof of
Theorem~\ref{thm:upper2} should go through with $e^{-s}$ replaced by $e^{-ds}$ and give
$\E[S^2]\le\E[S]+C\,n(1+L)\,N_M\,I_0(d)/(n-1)!$ with $I_0(d)=\int_0^\infty(1-e^{-s})^ne^{-ds}ds/s$; we have not
written this out, it has not been read, and we claim nothing for $d\ge2$ beyond Theorem~\ref{thm:all}.
\end{remark}

\subsection{The constant}\label{sec:const}

\begin{theorem}[asymptotic only]\label{thm:const2}
$\displaystyle\liminf_{n\to\infty}\frac{\E[S_n^2]}{n^2}\ \ge\ \frac1{2e^3}$. Consequently, by the upper half
$\E[S_n]\le(1+o(1))\,n/(e\log n)$ of~\eqref{eq:pittel}, which we cite from~\cite{Pit17} and do not reprove,
$\displaystyle\liminf_{n\to\infty}\frac{\E[S_n^2]}{\E[S_n]^2(\log n)^2}\ \ge\ \frac1{2e}$.
\end{theorem}

This is a statement about the limit inferior only: the parameters of the proof are sent to their limits
after $n$, and no explicit $n$ is attached to any constant; the explicit statement for finite $n$ remains
Theorem~\ref{thm:lower2}. Without the citation, Theorem~\ref{thm:one} ($\E[S_n]\le5n/\log n$) gives the ratio
statement with $1/(50e^3)$ in place of $1/(2e)$. Compare Theorem~\ref{thm:const} with $d=1$: the constant
$1/(2e^3)$ is the same, and the factor $\log n$ has disappeared. Together with Theorem~\ref{thm:upper2},
\[
0.0249=\frac1{2e^3}\ \le\ \liminf_{n\to\infty}\frac{\E[S_n^2]}{n^2}\ \le\ \limsup_{n\to\infty}\frac{\E[S_n^2]}{n^2}\ \le\ 6e^{21};
\]
nothing is proved about the existence of the limit.

\begin{proof}
We refine the proof of Theorem~\ref{thm:lower2}. Fix $0<\varepsilon<\frac14$, $K\ge1$, $A_0,B_0>0$ and
$0<\zeta\le\frac12$, and put $\theta=1/(2(1-\zeta))$. All $o(1)$ are uniform over the classes with
$K^2\sqrt n\le a\le n^{1-\varepsilon}$, $2\le b\le\sqrt n/K$ (so $m\le2n^{1-\varepsilon}$) and over
$s\in[L-A_0,L+B_0]$, as $n\to\infty$ with the five parameters fixed. Throughout, the firm variables are
restricted to $r_i\le\zeta/2$ for all $i$ and $P_A,P_B\le\zeta/2$; then $l_i\le\zeta/2$ and $u_i\le\zeta$.

\emph{Workers.} For $0\le z\le\zeta$, $-\log(1-z)\le z+z^2/(2(1-z))\le z+\theta z^2$. Since $\max_iu_i\le\zeta$,
every pair of \textup{(G)} has $z_{ij}\in[0,\zeta]$ and $z_{ij}^2\le u_i^2v_j^2$. We now keep the exact
set \textup{(G)}. For $j\notin D$ the firms are those with $i\ne j$, and
\[
\int_0^1e^{-(s-u_j)y-\theta q_uy^2}\,dy\ \ge\ F(s-u_j)\,e^{-2\theta q_u/(s-u_j)^2}\ \ge\ F(s)\,e^{u_j\mu(s)-2\theta q_u/(s-\zeta)^2},
\]
where $\mu=-(\log F)'$ is nonincreasing, $\mu(s)\le1/s$ and $s\mu(s)=\rho(s)=1-s/(e^s-1)$, as in
Proposition~\ref{prop:window}. For $j\in A$ the coefficients of $w_j$ and $q_j$ are $s'=s-u_j-u_{j'}$ and
$c'=s_A-l_j-l_{j'}$ with $s_A-\zeta\le c'\le s'$; as in Step~2 above the integral is at least
$G(c',s')e^{-6\theta q_u/c'^2}\ge G(s_A,s)e^{-6\theta q_u/(s_A-\zeta)^2}$, because $G$ is decreasing in both
arguments. Since $\sum_{j\notin D}u_j=s-\sum_{i\in D}u_i$, the worker integral times $e^{-s}$ is at least
\begin{gather*}
e^{-s}F(s)^{n-m}G(s_A,s)^aG(s_B,s)^b\exp\Bigl(\rho(s)-\frac1s\sum_{i\in D}u_i-\kappa'q_u\Bigr),\\
\kappa'=\theta\Bigl(1+\frac{2(n-m)}{(s-\zeta)^2}+\frac{6a}{(s_A-\zeta)^2}+\frac{6b}{(s_B-\zeta)^2}\Bigr).
\end{gather*}
\emph{Firms.} Proceed as in Step~3 with
$\mathcal G=\{\alpha,\beta'\le\frac\zeta{2s},\ \max_i\delta_i\le\frac\zeta{2s}\}$. We have
$\frac1s\sum_{i\in D}u_i\le\alpha+\beta+\sum_{i\in D}\delta_i$, whose mean is at most $3m/n=o(1)$;
$\P(\mathcal G)\ge1-\frac{2sm}{\zeta n}-n(1-\frac\zeta{2s})^{n-1}=1-o(1)$; on $\mathcal G$,
$\kappa'\le\theta(1+2n/(s-\zeta)^2+6m/(s-\frac32\zeta)^2)$, so $\kappa'\E[q_u]\le4\theta+o(1)$; the factors
$\gamma_A,\gamma_B$ are at least $1-(1+se^{\zeta/2})e^{-s}$, whose $m$-th power is $1-o(1)$ because
$mL/n\to0$; and $\rho(s)=1-o(1)$. Jensen's inequality gives: inner integral
$\ge(1-o(1))\,e^{1-2/(1-\zeta)}Z$.

\emph{The integral in $s$.} $\int_{L-A_0}^{L+B_0}(1-e^{-s})^ne^{-s}\,ds/s\ge
\bigl((1-e^{-B_0}/n)^{n+1}-(1-e^{A_0}/n)^{n+1}\bigr)/((n+1)(L+B_0))=(1-o(1))(e^{-e^{-B_0}}-e^{-e^{A_0}})/(nL)$.
So $T(a,b)\ge(1-o(1))\,c_1\,\Lambda(a,b)/(nL)$ with
$c_1=e^{1-2/(1-\zeta)}(e^{-e^{-B_0}}-e^{-e^{A_0}})$.

\emph{The classes.} As in Step~5,
$\Lambda(a,b)\ge\eta_a\eta_b(n-a)^2\bigl(\frac{n-a}{n+b}\bigr)^{2b-3}\bigl(1-\frac{b^3}{(n-a)^2}\bigr)
\ge(1-o(1))\,e^{-2/K^2}\eta_a\eta_b\,n^2e^{-bx_a}$ with $x_a=2a/(n-a)$. Here $x_a\to0$ uniformly and
$x_a\sqrt n/K\ge2K$. Since $\sum_b\eta_bz^b=e^{-z}/(1-z)$, we have
$\sum_{b\ge2}\eta_be^{-bx}=(e^{-1}+o(1))/x$ as $x\to0$, and the part $b>\sqrt n/K$ of this sum is at most
$(\frac12e^{-2K}+o(1))/x_a$. Hence
$\sum_{2\le b\le\sqrt n/K}\eta_be^{-bx_a}\ge(e^{-1}-\frac12e^{-2K}-o(1))\,\frac n{2a}$, and
$\sum_{K^2\sqrt n\le a\le n^{1-\varepsilon}}\eta_a/a=(e^{-1}(\frac12-\varepsilon)+o(1))L$. Adding the
classes $(b,a)$,
\[
\E[S_n^2]\ \ge\ (1-o(1))\,n^2\,c_1\,e^{-2/K^2}\bigl(e^{-1}-\tfrac12e^{-2K}\bigr)\,e^{-1}\bigl(\tfrac12-\varepsilon\bigr).
\]
Let $n\to\infty$, then $\zeta\to0$ and $A_0,B_0\to\infty$ (so that $c_1\to e^{-1}$), $K\to\infty$ and
$\varepsilon\to0$.
\end{proof}

\section{Which configurations create the large second moment}\label{sec:config}

This section explains, without new proofs, where the mass of $\E[S_n^2]$ sits. The statements marked
\emph{heuristic} are computations in which every factor $1-z$ of the pair formula is replaced by $e^{-z}$.
What Section~\ref{sec:order} proves about them is this: an upper bound for every class, of the same form but
with $e^{-ab/n}$ in place of $e^{-2ab/n}$ and with the constant $e^{21}$ (Theorem~\ref{thm:upper2}); and a lower
bound of matching form on the classes of the region $\mathrm{Reg}$ of Theorem~\ref{thm:lower2} (and, by
Section~\ref{sec:proofs}, on the square $a,b\le\sqrt n$). The asymptotic equality~\eqref{eq:heur} itself is not
proved. The tables are simulations; they illustrate the mechanism and are not used in any proof.

\subsection{Classes of pairs}

Let $M$ and $M'$ be two stable matchings of the same market. The firms on which they differ are permuted in
cycles, and on each cycle either every firm prefers $M$ and every worker prefers $M'$ (type~A), or the
reverse (type~B); this is condition (T) of Lemma~\ref{lem:pair}. Let $a$ be the number of firms in cycles of
type~A and $b$ the number in cycles of type~B. The pair is \emph{comparable} in the lattice of stable
matchings exactly when $b=0$ or $a=0$. $T(a,b)$ is the expected number of ordered pairs of stable matchings
of class $(a,b)$, so that $\E[S_n^2]=\sum_{a,b}T(a,b)$ and $T(0,0)=\E[S_n]$.

\subsection{The factor $e^{-2ab/n}$ (heuristic)}

For $m=a+b\ll n/\log n$ the computation gives
\begin{equation}\label{eq:heur}
\frac{T(a,b)}{\E[S_n]}\ \approx\ \eta_a\,\eta_b\,e^{-2ab/n},\qquad \eta_k\to e^{-1}.
\end{equation}
Three factors enter. Choosing the moved firms and paying for their scores gives
$\prod_{k<m}(n-k)/(n+k)\approx e^{-(a+b)^2/n}$. The same-type interaction of Proposition~\ref{prop:exact}
gives $e^{(a^2+b^2)/n}$: the workers of the type-A cycles see the firms' scores in the \emph{better} of the
two matchings, $s_A=s-P_A$, instead of $s$, and $(s/s_A)^a\approx e^{a\cdot a/n}$. The product is
$e^{-2ab/n}$. Finally there is a cut-off: the workers of a moved cycle contribute a factor of about
$\exp(-a\,e^{-s_A})$ with $e^{-s_A}\approx n^{-1+a/n}$, which is negligible for $a\ll n/\log n$ and kills the
classes with $a\gg n\log\log n/\log n$.

So the classes that count are those in the \emph{hyperbolic region} $ab\lesssim n$, $a+b\lesssim n/\log n$:
\begin{itemize}
\item the square $a,b\le\sqrt n$, of total weight of order $n$. This is all that the first approximation
(Lemma~\ref{lem:lower}, Theorems~\ref{thm:one}--\ref{thm:all}, and the Lean proof) sees;
\item the two arms $\sqrt n\le a\le n/\log n$, $b\le n/a$ and its mirror image: many firms move one way and
few the other way. Each arm has weight $e^{-2}\frac n2\log(m_*/\sqrt n)$ with $m_*$ of order $n/\log n$, that
is $e^{-2}n(\frac14\log n-\frac12\log\log n+O(1))$.
\end{itemize}
The arms carry the factor $\log n$ that turns $\E[S_n^2]\asymp n\,\E[S_n]$ into $n\log n\,\E[S_n]\asymp n^2$.
In lattice terms, and in the market conditioned on a matching $M$ being stable (a conditioning that favours
markets with many stable matchings): the heuristic value of the expected number of stable matchings $M'$
comparable to $M$ and differing from it on exactly $a$ firms is about $2e^{-1}=0.74$ for every $a$ up to about
$n/\log n$, and each of them comes with a number of order $n/a$ of further matchings obtained by also moving a
few firms the other way. These are ratios of expectations, $(T(a,0)+T(0,a))/\E[S_n]$ (both directions counted), not statements
about a typical market, and the limit is approached slowly: in the independent simulation of Table~\ref{tab:shares} at $n=200$ the number is $0.63$ at
$a=6$, $0.41$ at $a\approx21$ and $0.20$ at $a\approx42$.

\subsection{Why the first approximation missed it}

Lemma~\ref{lem:lower} bounds every factor $g_{ij}$ below by $1-u_iv_j$ and so treats the two types alike. That
is exact for a firm and a worker of different types and loses $p_iq_j$ for equal types
(Proposition~\ref{prop:exact}). For $m\le\sqrt n$ the loss is a bounded factor, which is why the lower bounds
of Theorems~\ref{thm:one}--\ref{thm:all} have the right order within that range and why nothing looked wrong:
the simulated $\E[S\mid M_0\text{ stable}]$ exceeded the bound only by a factor between two and four at
$n\le800$. The missing classes become dominant only logarithmically.

\subsection{Simulations}

We sampled the market conditioned on $M_0$ being stable (Gibbs sampler), enumerated all its stable
matchings $M'$, and classified them by $(a,b)$: the number of moved firms that prefer $M_0$ and the number
that prefer $M'$. The mean number of $M'$ in a set of classes is the sum of $T(a,b)/\E[S]$ over that set,
exactly. Table~\ref{tab:classes} compares it with two computed quantities: $\mathcal F$, the heuristic of this
section evaluated by numerical integration (it includes the cut-off), and $\mathcal O$, the same without the
term $p_iq_j$, which is what Lemma~\ref{lem:lower} counts. Neither is a bound.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rr rrr rrr rrr@{}}
\toprule
 & & \multicolumn{3}{c}{all $M'\neq M_0$} & \multicolumn{3}{c}{$m\ge2\sqrt n$, $b=0$ or $a=0$} & \multicolumn{3}{c}{$m\ge2\sqrt n$, $a,b\ge2$}\\
$n$ & samples & sim. & $\mathcal F$ & $\mathcal O$ & sim. & $\mathcal F$ & $\mathcal O$ & sim. & $\mathcal F$ & $\mathcal O$\\
\midrule
50 & 6000 & 8.38 & 9.04 & 6.03 & 0.99 & 1.21 & 0.02 & 0.30 & 0.35 & 0.05\\
100 & 4000 & 18.6 & 19.4 & 10.6 & 3.24 & 3.56 & 0.05 & 1.48 & 1.59 & 0.16\\
200 & 3000 & 43.9 & 42.2 & 19.2 & 8.08 & 8.29 & 0.05 & 5.32 & 4.98 & 0.25\\
400 & 1500 & 86.8 & 92.5 & 35.1 & 17.9 & 19.4 & 0.08 & 15.8 & 16.4 & 0.57\\
800 & 500 & 232 & 204 & 65.7 & 47.8 & 41.9 & 0.09 & 59.4 & 47.1 & 1.04\\
\bottomrule
\end{tabular}
\caption{One extra worker: mean number of stable matchings $M'\ne M_0$ given that $M_0$ is stable, in all
classes and in the classes with $m=a+b\ge2\sqrt n$ moved firms. Standard errors of the first simulated
column: $0.13$, $0.42$, $1.7$, $3.4$, $19$. (Status: computation; simulation and floating point.)}\label{tab:classes}
\end{table}

The simulation follows $\mathcal F$ and not $\mathcal O$: at $n=400$ about two fifths of the stable matchings
$M'$ differ from $M_0$ on more than $2\sqrt n=40$ firms, where $\mathcal O$ puts less than one fiftieth.

An independent simulation, made with an independently written program during the third reading described in
Section~\ref{sec:num} (plain random markets, all stable matchings enumerated by
rotations, its own code) gives the shares of $\E[S_n^2]-\E[S_n]$ in Table~\ref{tab:shares}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$n$ & markets & $\E[S_n]$ & $\E[S_n^2]$ & comparable pairs & $ab\le n$ & $a+b\le\sqrt n$ & $a+b>n/\log n$\\
\midrule
50 & 200000 & 4.452 & 42.2 & 0.725 & 0.987 & 0.482 & 0.225\\
100 & 100000 & 7.556 & 148.1 & 0.623 & 0.978 & 0.409 & 0.203\\
200 & 40000 & 13.155 & 533.9 & 0.546 & 0.975 & 0.343 & 0.184\\
\bottomrule
\end{tabular}
\caption{Plain simulation (independently written program). The last four columns are shares of $\E[S_n^2]-\E[S_n]$. Standard
errors of $\E[S_n^2]$: $0.44$, $3.1$, $16.4$. (Status: computation; simulation.)}\label{tab:shares}
\end{table}

Almost all pairs have $ab\le n$; the share within distance $\sqrt n$ falls with $n$; about a fifth of the
pairs differ on more than $n/\log n$ firms.

\paragraph{What the simulations do not show.} They do \emph{not} show the order $n^2$. In
Table~\ref{tab:shares}, $\E[S_n^2]/n^2$ is $0.0169$, $0.0148$, $0.0134$ for $n=50,100,200$: it decreases. The
heuristic predicts this. With $\E[S_n]=n/(e\log n)$, the sum of $\mathcal F$ over all classes gives
$\E[S_n^2]/n^2\approx0.0189$, $0.0163$, $0.0150$, $0.0144$, $0.0141$ for $n=50$, $100$, $200$, $400$, $800$ and
$0.0142$, $0.0145$, $0.0154$, $0.0162$ for $n=3200$, $10^4$, $10^5$, $10^6$: a minimum near $n=10^3$ and a slow
rise afterwards towards $e^{-3}/2=0.0249$. (In the expansion
$\E[S_n^2]/n^2\approx e^{-3}(\frac12-\log\log n/\log n+c_n/\log n)$ the term $c_n/\log n$ is positive and
shrinking, and at these sizes it outweighs the growth of $-\log\log n/\log n$; equivalently, the sum of
$\mathcal F$ divided by $e^{-2}n$ is $1.89$, $2.30$, $2.69$, $3.56$, $4.50$ for $n=800$, $3200$, $10^4$, $10^5$,
$10^6$, against $\frac12\log n-\log\log n=1.44$, $1.95$, $2.38$, $3.31$, $4.28$.) At $n=800$ our two runs of the
sampler for the market conditioned on $M_0$ being stable disagree by about two standard errors: the earlier run
($173$ stable matchings per stable $M_0$, standard error $22$; Table~\ref{tab:sim}) gives $\E[S_n^2]=6689$, that
is $0.0105\,n^2$, while the later one ($233$, standard error $19$; Table~\ref{tab:classes}) gives, with
$\E[S_n]=38.6$, about $9000$, that is $0.0141\,n^2$. We draw no conclusion at $n=800$. No
$n$ within reach of simulation separates $n^2$ from $n^2/\log n$. The simulations are evidence for the mechanism (which classes carry the pairs), not
for the order; the order rests on the proofs of Section~\ref{sec:order}.

\subsection{The same configurations in the balanced market (heuristic)}

In the balanced market $\E[S]\sim e^{-1}n\log n$ comes from $n\int ds/s$ over $\log n\le s\le n/\log n$, with
the same correction constant $e^{-1}$. For pairs the computation has no factor $e^{-s}$, and for $s$ in the
bulk of that range $e^{-s_A}$ is far below $1/n$ for every $a\le n/2$, so the cut-off is of order $n$. The
classes with $ab\le n$ then contribute
\[
\E[S]\cdot e^{-2}\,\frac n2\,\bigl(\log n+O(1)\bigr)=\tfrac12e^{-3}(n\log n)^2\,(1+o(1)),
\]
and the remaining classes, in which the two matchings are nearly independent, contribute
$\E[S]^2=e^{-2}(n\log n)^2$. The total is $(e^{-2}+\frac12e^{-3})(n\log n)^2$, the theorem of Lennon and
Pittel~\cite{LP09}. So the term $\frac12e^{-3}$ of that theorem is the contribution of the comparable and
nearly comparable pairs, with no free parameter. With one extra worker the same pairs give $n^2/(2e^3)$,
while $\E[S]^2$ drops to $n^2/(e\log n)^2$: the two terms change places. This is a comparison of leading
constants only. We have not compared it with the steps of the proof in~\cite{LP09}, and we have not tested it
class by class in simulations of the balanced market; the method of Theorem~\ref{thm:upper2} does not apply
there as written, because without the factor $e^{-s}$ the integral $I_0$ diverges on the orthant.

\section{What is machine-checked and public, and what the formal statement says}\label{sec:lean}

On the site where the refutation was submitted the two problems are called ``Pittel's second-moment conjecture
for nearly balanced markets'' (the general statement, identifier \texttt{Arxiv.1701.08900.second\_moment}) and
its one-extra-worker case (\texttt{Arxiv.1701.08900.second\_moment\_one\_extra\_worker}). This section separates the public, machine-checked refutation from the stronger results of
Section~\ref{sec:order}, which exist on paper only.

\subsection{The formal statement}

The conjecture was formalised in Lean~4 in the \emph{formal-conjectures} library, contributed by B.~Cowgill
and merged there on 9 November 2026. The statement and the model are in the files
\begin{center}
\small\texttt{FormalConjectures/Arxiv/1701.08900/SecondMoment.lean}\\
\texttt{FormalConjecturesForMathlib/Combinatorics/StableMarriage/Unbalanced.lean}
\end{center}
The statement for one extra worker is
\begin{verbatim}
theorem second_moment_one_extra_worker :
    exists C : Real, 0 < C /\ (eventually, for n : Nat in atTop),
      secondMomentNumStableMatchings n (n + 1) <=
        C * (expectedNumStableMatchings n (n + 1)) ^ 2
\end{verbatim}
(here and below the Unicode symbols of the Lean source are transliterated: \texttt{exists} for
$\exists$, \texttt{/\textbackslash} for $\wedge$, ``eventually'' for the filter quantifier,
\texttt{not} for $\neg$, \texttt{<=} for $\le$)
and the general statement \texttt{second\_moment} asserts the same, with $n+d_n$ in place of $n+1$, for every
sequence $d$ with $d_n\ge1$ and $d_n/n\to0$ (the constant may depend on the sequence).

\subsection{Do the formal definitions match the problem?}

We compared the definitions with Section~1.1, item by item.
\begin{itemize}
\item \emph{Preferences.} \texttt{Profile n m} consists of a rank function for each of the $n$ firms (a
permutation of the $m$ workers) and for each of the $m$ workers (a permutation of the $n$ firms); a smaller
rank is preferred. \texttt{uniformProfile} is the uniform law on the finite set of profiles. So the $n+m$
rankings are independent and uniform over strict orders, as in~\cite{Pit17}.
\item \emph{Matchings.} \texttt{Matching n m} is an embedding of the firms into the workers: every firm is
matched and $m-n$ workers are not. This is Pittel's notion for $n_1=n\le n_2=m$.
\item \emph{Stability.} \texttt{IsBlockingPair p mu i j} says: $\mu(i)\ne j$, firm $i$ ranks $j$ above
$\mu(i)$, and every firm $k$ with $\mu(k)=j$ is ranked by $j$ below $i$. The last clause is empty when $j$ is
unmatched, so an unmatched worker blocks with any firm that prefers it. This is the definition of
Section~1.1.
\item \emph{The two moments.} \texttt{numStableMatchings} counts the stable embeddings, and the two
quantities in the statement are the integrals of this count and of its square (squared as a real number)
against \texttt{uniformProfile}. With $m=n+1$ they are $\E[S_n]$ and $\E[S_n^2]$.
\item \emph{The asymptotic relation.} ``$\E[S^2]=O(\E^2[S])$'' is rendered as: there is $C>0$ such that the
inequality holds for all sufficiently large $n$.
\end{itemize}
A numerical confirmation, by two independently written programs, that the rank model of the formal definitions,
as re-implemented from the definitions (the enumeration was not run on the Lean code itself), is the
model of this paper: exhaustive enumeration of all profiles gives $\E[S_2]=\frac{25}{24}$, $\E[S_2^2]=\frac98$ ($288$
profiles) and $\E[S_3]=\frac{4277}{3888}$, $\E[S_3^2]=\frac{40657}{31104}$ ($17{,}915{,}904$ profiles), the
values given by the integral formulas of Sections~\ref{sec:one} and~\ref{sec:pairs}.

Two differences of scope should be kept in mind. First, the conjecture in~\cite{Pit17} is about every regime
with $n_2/n_1\to1$; the formal statement \texttt{second\_moment\_one\_extra\_worker} is the single case
$n_2=n_1+1$, and \texttt{second\_moment} quantifies over all sequences with $d_n/n\to0$, so one sequence
refutes it. Second, the page of the problem on the site to which the refutation was submitted (lefttosolve.com) carried,
when we read it on 28 November 2026, the label ``Refutation accepted $\cdot$ statement being verified $\cdot$
checked by Lean here'', with the explanation that the formal statement must still be checked against the
original problem before the refutation counts as solving it. We do not know what that check will consist of;
the comparison above is ours.

\subsection{What the merged Lean file proves}

The file
\begin{center}
\small\texttt{proofs/Arxiv.1701.08900.second\_moment\_one\_extra\_worker.lean}
\end{center}
($4{,}184$ lines; axioms
\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) was merged into the public repository
\texttt{lefttosolve2/open-math-agents} on 28 November 2026 (pull request 14797), after the Lean kernel
accepted it against the statement above. Its three main statements are, with $L=\log n$:
\begin{verbatim}
theorem expected_le (n : Nat) (hn : 200000 <= n) :
    expectedNumStableMatchings n (n + 1) <= 10 * n / Real.log n

theorem second_moment_lower (P n : Nat) (hP : 200 <= P) (hn : n = 16 * P ^ 4) :
    Real.exp (-75) * (n : Real) ^ 2 / (115200 * Real.log n) <=
      secondMomentNumStableMatchings n (n + 1)

theorem OMA.disproof :
    not (type_of% @Arxiv.<<1701.08900>>.second_moment_one_extra_worker)
\end{verbatim}
In words: $\E[S_n]\le10n/\log n$ for $n\ge2\cdot10^5$; $\E[S_n^2]\ge e^{-75}n^2/(115200\log n)$ along the
sequence $n=16P^4$, $P\ge200$; hence, for every $C$, the inequality $\E[S_n^2]\le C\,\E[S_n]^2$ fails for
some arbitrarily large $n$ of this form, which contradicts ``for all sufficiently large $n$''. The upper
bound on the mean is proved inside the file; it does not rely on~\cite{Pit17}. The merged file also contains the negation of the general formal statement, as the theorem
\texttt{OMA.not\_second\_moment\_general}, obtained from the sequence $d_n=1$. The submission against the
general statement itself is a companion file with the same proof, ending in the corresponding
\texttt{OMA.disproof} (\texttt{proofs/Arxiv.1701.08900.second\_moment.lean}, pull request 15561, opened
28 November 2026); it was merged on 29 November 2026.

The formal proof follows the first approximation of Section~1.4, by a route adapted to the proof assistant:
no continuous scores (a counting lemma for rankings gives the cube integrals directly), a sufficient event
for a pair of matchings with $2\le a,b\le\sqrt n/4$ moved firms of each type, and one-dimensional Laplace
integrals. Its constants are much weaker than those of Theorem~\ref{thm:one}.

\textbf{What it does not prove.} The Lean file gives a lower bound of order $n^2/\log n$ for $\E[S_n^2]$ on a
sparse sequence of $n$. It contains no upper bound for $\E[S_n^2]$, no lower bound of order $n^2$, and
nothing of Proposition~\ref{prop:exact}. Theorem~\ref{thm:order} is not formalised.

\section{Exact and numerical checks}\label{sec:num}

None of the following is used in the proofs.

\paragraph{Exact checks.} For $(n,d)=(2,1),(3,1),(4,1),(2,2),(2,3),(3,2),(4,2)$ we integrated the pair
formula of Lemma~\ref{lem:pair} symbolically for every permutation and every type pattern. The sum,
multiplied by $N_M$, equals $\E[S^2]$ computed by exhaustive enumeration of all preference
profiles in the five cases where that is feasible: $\frac98$ for $(2,1)$,
$\frac{40657}{31104}$ for $(3,1)$, $\frac{17}{16}$ for $(2,2)$, $\frac{83}{80}$ for $(2,3)$ and
$\frac{90007}{77760}$ for $(3,2)$. (For $(3,2)$ the enumeration is over the profiles in which the
first firm's list is in a fixed order; relabelling the workers maps every profile to one of these
and preserves $S$, so the values are exact.) For $(4,1)$ it equals $\frac{3652990993}{2388787200}$, the
value of an exact count in the rank model in which the firms' rankings are enumerated and the
workers' rankings are counted in closed form (there are about $1.6\cdot10^{15}$ profiles); for
$(4,2)$ no independent value is available. The right side of
Lemma~\ref{lem:sum} is $1.0787$, $1.1949$, $1.3351$ for $(n,1)$, $n=2,3,4$, below the exact values
$1.1250$, $1.3071$, $1.5292$.

\paragraph{Simulations for $d=1$.} Dividing Lemma~\ref{lem:sum} by $\E[S]=N_MJ_0$ gives
$\E[S\mid M_0\text{ stable}]\ge\E[W\mid M_0\text{ stable}]$, where
$W=\sum_md_2(m)\,e_m(x_1y_1,\dots,x_ny_n)$ and $e_m$ is the elementary symmetric polynomial. Both
sides were estimated with a Gibbs sampler for the market conditioned on $M_0$ being stable
(Table~\ref{tab:sim}). The table also shows the lower bound on $\E[S^2]$ obtained by evaluating
Proposition~\ref{prop:window} numerically (trapezoid rule in $s$, the best $z$ on a grid, all $m$)
and inserting it in Lemma~\ref{lem:sum}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & proved bound & Lemma~\ref{lem:sum}, right side & $\E[S^2]$ & $\E[S]^2$ & $\E[S^2]/\E[S]^2$\\
\midrule
100 & 13.6 & 57 & 144 & 55.6 & 2.6\\
200 & 85.6 & 175 & 522 & 171 & 3.1\\
400 & 405 & 551 & 1898 & 486 & 3.9\\
800 & 1706 & 2138 & 6689 & 1490 & 4.5\\
\bottomrule
\end{tabular}
\caption{One extra worker. Column 2 is the lower bound on $\E[S^2]$ given by
Proposition~\ref{prop:window} and Lemma~\ref{lem:sum}, evaluated numerically; columns 3--6 are
Monte Carlo estimates (relative standard errors between $0.02$ and $0.13$). Status: computation.}\label{tab:sim}
\end{table}

The inequalities column $2\le$ column $3\le$ column $4$ hold in every row, and at $n=800$ the proved
lower bound already exceeds the simulated $\E[S]^2$. Column 2 divided by $n^2/\log n$ equals
$0.0063$, $0.0114$, $0.0152$, $0.0178$ for $n=100,\dots,800$, and $0.0219$, $0.0230$, $0.0235$ for
$n=10^4,10^5,10^6$; it increases to the constant $1/(2e^3)=0.0249$ of Theorem~\ref{thm:const}.
Column 3 divided by $n\,\E[S]$ is between $0.062$ and $0.077$ for $n=100,\dots,800$, close to the
value $e^{-2}/2=0.068$ predicted by the proof of Theorem~\ref{thm:const}. The simulated
$\E[S\mid M_0\text{ stable}]$ is two to four times larger than column~3 divided by $\E[S]$, and the
factor grows with $n$: this is the loss in Lemma~\ref{lem:lower}, which comes from pairs of moved firms of
the same type (Proposition~\ref{prop:exact}); see Section~\ref{sec:config}.

\paragraph{Exact values by class (status: certified by exact rational arithmetic and re-verified by an
independently written program).} With $g_{ij}$ written as
in Proposition~\ref{prop:exact}, we computed $T(a,b)$ exactly for $d=1$ and $n\le5$. The sum over the classes
equals $\frac98$, $\frac{40657}{31104}$ and $\frac{3652990993}{2388787200}$ for $n=2,3,4$, the values of
$\E[S^2]$ obtained by enumeration of preference profiles. For $n=5$ it gives
\[
\E[S_5]=\frac{28875460604909}{23328000000000}=1.237803,\qquad
\E[S_5^2]=\frac{242866775489460553}{136048896000000000}=1.785143 .
\]
Enumeration of the profiles is out of reach at $n=5$ (there are about $5.8\cdot10^{26}$), and so is the exact
formula at $n=6$. An independently written program, with $g_{ij}$ coded from Lemma~\ref{lem:pair} rather than from
Proposition~\ref{prop:exact}, gives the same two values at $n=5$: the fractions agree to the last digit, and
its plain Monte Carlo over $3{,}000{,}000$ markets gives $1.23799$ (standard
error $0.00029$) and $1.78598$ ($0.00110$). In all cases $T(a,b)=T(b,a)$. For $n=4$ and $\sigma=(12)(34)$ the
two patterns with equal types have probability $\frac{98267569}{17199267840000}$ each and the two mixed
patterns $\frac{674041}{268738560000}$ each: equal types are $2.28$ times more likely, which is the term
$p_iq_j$ of Proposition~\ref{prop:exact}.

\paragraph{The classes, and the bound of Theorem~\ref{thm:upper2}.} The simulations of the classes are in
Section~\ref{sec:config} (Tables~\ref{tab:classes} and~\ref{tab:shares}). In them, the ratio of $T(a,b)$ to
the expression $(n+1)n\,I_0\,\eta_a\eta_b\,c(a,b)$ of the proof of Theorem~\ref{thm:upper2} is at most
$0.35$ on every class with enough observations ($n=50,100,200$, independent program) and at most $0.33$ on every
block of classes ($n=100,200,400$, ours); the theorem allows $e^{21}$. At $n=5$ the exact ratios are between
$0.002$ and $0.09$. All identities and elementary inequalities used in Section~\ref{sec:order} were also
tested on random values by two independently written programs.

\paragraph{General $d$.} For $n\in\{10^4,10^5,10^6\}$ and $d$ between $1$ and $n/10$, the numerical
value of the bound of Proposition~\ref{prop:window} for $\E[S^2]$, divided by the same bound for
$\E[S]$ (the term $m=0$) and by $\min(n,N^2)$, stays between $0.04$ and $0.22$ while $\min(n,N^2)$
varies over three orders of magnitude, in agreement with the form of Theorem~\ref{thm:all}(a).

\paragraph{Independent verification, and its limits.} The arguments of this paper were checked, at the author's
direction, by \emph{independent AI-assisted readings}. By this we mean a separate run of the AI system named in
the statement at the end of the paper, set up to re-derive the argument line by line and to write its own
programs, without access to the programs of the first derivation. There were three such readings.

\emph{First reading (27 November 2026).} An earlier version of the argument, for one extra worker and with a
cruder form of Proposition~\ref{prop:window} (constants $e^{-20}/1440$ and $25$, threshold $n\ge10^4$), was
re-derived line by line. With an independently written program this reading
\begin{itemize}
\item enumerated all $288$ preference profiles for $n=2$ and all $17{,}915{,}904$ profiles for
$n=3$ (with $d=1$), directly in the rank model, and obtained $\E[S]=\frac{25}{24}$,
$\frac{4277}{3888}$ and $\E[S^2]=\frac98$, $\frac{40657}{31104}$, as well as the probability that
$M_0$ and $M_0\sigma$ are both stable for each $\sigma$: $\frac1{72}$ for the transposition
($n=2$), $\frac{119}{46656}$ for each transposition and $\frac1{2048}$ for each $3$-cycle ($n=3$);
\item evaluated the pair formula of Lemma~\ref{lem:pair} exactly and obtained the same numbers, each of the
two types contributing exactly one half;
\item for $n=4$ and $\sigma=(12)(34)$ obtained $\frac{98267569}{17199267840000}$ for each pattern
with equal types and $\frac{674041}{268738560000}$ for each mixed pattern, identical to our
values, and confirmed them by a direct Monte Carlo experiment in the score model;
\item checked the statements quoted from~\cite{Pit17} against the text of that paper.
\end{itemize}
It found no gap.

\emph{Second reading (27 November 2026).} It covered the case of $d$ extra workers in
Lemmas~\ref{lem:one}--\ref{lem:d2}, Proposition~\ref{prop:window}, Lemma~\ref{lem:upper} and the proofs of
Theorems~\ref{thm:one}--\ref{thm:all}. With its own program it enumerated all profiles for $(n,d)=(2,2)$ and
$(2,3)$ ($9{,}216$ and $460{,}800$ profiles) and, for $(3,2)$, all profiles up to relabelling of the workers
($111{,}974{,}400$ profiles with the first firm's list fixed, out of $13{,}436{,}928{,}000$), and found
$(\E[S],\E[S^2])=(\frac{49}{48},\frac{17}{16})$, $(\frac{81}{80},\frac{83}{80})$ and
$(\frac{408947}{388800},\frac{90007}{77760})$, the values given by Lemma~\ref{lem:one} and by the pair formula,
and no pair of stable matchings with different sets of unmatched workers; it reproduced column~2 of
Table~\ref{tab:sim} with its own quadrature (its values are higher by a factor of at most $1.015$); it compared
the bound of Proposition~\ref{prop:window} with a Monte Carlo evaluation of $J_m$ itself for $(n,d)=(100,1)$
and $(200,5)$ (the bound was below in every case); and it recomputed all constants. It found no gap; its
corrections (a missing hypothesis $z<1$ in Proposition~\ref{prop:window}, three rounded numbers in the proof of
Theorem~\ref{thm:one}, and some wording) are incorporated.

\emph{Third reading (28 November 2026).} Section~\ref{sec:order} was written on 28 November 2026. The third
reading went through Proposition~\ref{prop:exact} and the proofs of Theorems~\ref{thm:upper2},
\ref{thm:lower2} and~\ref{thm:const2} step by step and found no gap. It re-derived the ``only if'' half of
Lemma~\ref{lem:pair}, which the upper bound needs; enumerated all profiles for $n=2,3$; computed $\E[S_n]$
and $\E[S_n^2]$ exactly from the pair formula for $n\le5$ with an independently written program (identical
fractions to ours); ran plain simulations for $n=50,100,200$ in which every ordered pair of stable matchings
is classified (Table~\ref{tab:shares}); and tested each identity and inequality of Section~\ref{sec:order} on
random values. Its corrections are incorporated: the thresholds and constants of Theorem~\ref{thm:lower2} (the
constant quoted for $n\ge10^7$ is the one the proof gives there, and the larger constant is stated only as a
limit inferior), the remark that the lower bound holds for all $n$ because $S_n\ge1$, the dependence of the
ratio statement of Theorem~\ref{thm:const2} on the upper half of~\eqref{eq:pittel}, and the plain statement
that simulations do not show the order $n^2$ (Section~\ref{sec:config}). The statement for $d$ extra workers
in the last remark of Section~\ref{sec:order} was not checked and is not claimed. The third reading then went
through the whole paper against its sources (the quotation from~\cite{Pit17}, the merged Lean file, the formal
definitions), and its corrections of wording are incorporated.

\emph{What the third reading did not verify, and what covers it.} Of Sections~\ref{sec:one}
to~\ref{sec:proofs} it verified Lemma~\ref{lem:one} and Lemma~\ref{lem:pair} (both directions) and went
closely through Lemmas~\ref{lem:lower} and~\ref{lem:sum}. It did \emph{not} verify Lemma~\ref{lem:d2},
Proposition~\ref{prop:window}, Lemma~\ref{lem:upper}, or the proofs of
Theorems~\ref{thm:one}, \ref{thm:const} and~\ref{thm:all} in Section~\ref{sec:proofs}; for these the only
checks are the first two readings. What is machine-checked is exactly the content of Section~\ref{sec:lean}:
there is no $C$ with $\E[S_n^2]\le C\,\E[S_n]^2$ for all large $n$, together with the two bounds of the Lean
file ($\E[S_n]\le10n/\log n$ for $n\ge2\cdot10^5$, and the lower bound for $\E[S_n^2]$ along $n=16P^4$). So the
failure of the conjecture for one extra worker does not depend on any paper proof.
Theorems~\ref{thm:one}, \ref{thm:const}, \ref{thm:all} and Corollary~\ref{cor:all} (explicit constants,
fixed $d$, all $d$) are paper proofs checked by the first two readings; Theorem~\ref{thm:order} and
Proposition~\ref{prop:exact} are paper proofs checked by the third. Section~\ref{sec:order} uses from the
earlier sections only Lemma~\ref{lem:pair}, the inequality for $F$ from the proof of Lemma~\ref{lem:upper},
and, for the ratio, $\E[S_n]\asymp n/\log n$, which is also Pittel's theorem~\eqref{eq:pittel}.

\emph{Limits.} The case $n=4$ was not enumerated over all profiles. The explicit theorems start at $n=100$,
$n=10^4$ and $n=10^7$, beyond the range of the simulations, and rest on the proofs alone. The numerical
evaluations use floating point, not interval arithmetic. The simulations of the market conditioned on $M_0$
being stable were not rerun by the readings. All three readings were carried out with the same AI system as
the first derivation, so they may share blind spots. The results have not yet been peer reviewed, and no
specialist in random matching has checked the proofs. Only the refutation described in Section~\ref{sec:lean}
is formalised (by a different, cruder route); Theorem~\ref{thm:order} is not. Novelty: the results were not
found in a bounded literature search (arXiv listings, the papers citing~\cite{Pit17} as listed by one citation
index, public code repositories, on 28 November 2026); MathSciNet, zbMATH and Google Scholar were not searched,
and a failed search does not establish novelty.

\section{What replaces the conjecture, and what is not known}\label{sec:remains}

\paragraph{One extra worker (proved).} By Theorem~\ref{thm:order}, the statement that replaces
$\E[S_n^2]=O(\E[S_n]^2)$ is $\E[S_n^2]\asymp n^2$, that is $\E[S_n^2]/\E[S_n]^2\asymp(\log n)^2$.

\begin{conjecture}[sharp form]\label{conj:sharp}
$\E[S_n^2]\sim n^2/(2e^3)$, that is $\E[S_n^2]/\E[S_n]^2\sim(\log n)^2/(2e)$. More precisely,
$\E[S_n^2]/\E[S_n]=e^{-2}n\bigl(\tfrac12\log n-\log\log n+O(1)\bigr)$.
\end{conjecture}

The lower half, $\liminf\E[S_n^2]/n^2\ge1/(2e^3)$, is Theorem~\ref{thm:const2}. The existence of the limit and
the upper half are not proved. The reasons to believe the conjecture are the heuristic~\eqref{eq:heur} with
its cut-off, the agreement of that heuristic with the simulated classes (Table~\ref{tab:classes}), and the
fact that the same computation reproduces the term $\frac12e^{-3}(n\log n)^2$ of the theorem of Lennon and
Pittel (Section~\ref{sec:config}). A proof of the upper half would need three things that
Theorem~\ref{thm:upper2} does not have: the sharp constant in place of $e^{21}$ (concentration of the scores
on the set used in the lower bound), the weight $e^{-2ab/n}$ in place of $e^{-ab/n}$, and a proof that the
classes with $a$ above $n/\log n$ are negligible.

\paragraph{More extra workers (open).} Theorem~\ref{thm:all} gives $\E[S^2]/\E[S]\ge c\min(n,N^2)$ for every
$d$. For $d=1$ this is not sharp. We expect the truth to be of order
$\min\bigl(N^2,\ n(1+\log^+(N^2/n))\bigr)$: the factor $\rho\approx1-1/N$ per moved firm cuts the classes at
$m\approx N$, and the sum of $e^{-2ab/n}$ over $a+b\le N$ is of this order. Nothing of this is proved for
$d\ge2$. At the other end, $\E[S^2]=O(\E[S]^2)$ is a theorem for $d=0$~\cite{LP09}, and we expect it to hold
when $d/n$ is bounded away from $0$, where $\E[S]$ is bounded by~\eqref{eq:pittel}.

\paragraph{What a large second moment does and does not say.} The conjecture was meant to give that $S$ is
of the order of $\E[S]$ with probability bounded away from $0$. The growth of $\E[S^2]/\E[S]^2$ does not
decide this, in either direction. A large second moment does not show that a typical market has a widely
variable number of stable matchings: $\E[S_n^2]$ can be carried by rare markets with very many stable matchings.
Nothing is proved about this. In simulations (status: simulation, independently written program; $n=50,100,200$) the hundredth
of the markets with the most stable matchings carries $0.28$, $0.35$, $0.40$ of the sum of $S^2$, and the tenth
with the most carries $0.68$, $0.74$, $0.80$. What the second moment
method now yields is only the Paley--Zygmund bound $\P(S_n\ge\frac12\E[S_n])\ge\E[S_n]^2/(4\E[S_n^2])\ge
c/(\log n)^2$, a lower bound that tends to $0$. Any statement about the typical size of $S_n$ requires additional
probability bounds, which we do not have.

\begin{conjecture}[numerical evidence only]\label{conj:typical}
With one extra worker, $\mathrm{Var}(\log S_n)\to\infty$.
\end{conjecture}

\paragraph{Open question.} Does $S_n/\E[S_n]\to0$ in probability with one extra worker, or is
$\P(S_n\ge c\,\E[S_n])$ bounded away from $0$ for some $c>0$, as Pittel's conjecture intended? The data below do
not point either way.

The evidence is plain simulation of markets with one extra worker (status: computation):

\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & samples & mean & median & $\P(S\ge\text{mean})$ & $\P(S\ge\text{mean}/2)$ & $\mathrm{Var}(\log S)$\\
\midrule
25 & 240000 & 2.74 & 2 & 0.373 & 0.672 & 0.45\\
50 & 100300 & 4.49 & 3 & 0.311 & 0.560 & 0.68\\
100 & 25000 & 7.46 & 4 & 0.326 & 0.625 & 0.90\\
200 & 12030 & 13.07 & 8 & 0.297 & 0.530 & 1.16\\
400 & 3600 & 22.05 & 12 & 0.293 & 0.516 & 1.40\\
\bottomrule
\end{tabular}
\end{center}

$\mathrm{Var}(\log S)$ grows over the whole range, by about $1.5$ per unit of $\log\log n$, whereas in the
balanced market it decreases (from $0.37$ at $n=25$ to $0.21$ at $n=400$); this is the basis of
Conjecture~\ref{conj:typical}. A growth like a multiple of $\log\log n$ is far too slow for simulation to
settle. On the other hand $\P(S\ge\text{mean}/2)$ stays near one half over this range (the independent
samples give $0.557$, $0.626$, $0.525$ at $n=50,100,200$), so the table gives no support to
$S_n/\E[S_n]\to0$; that is why it is stated as a question. In the balanced market, by contrast, a
computer-checked proof made public by Cowgill as a Lean repository in November 2026~\cite{Cow26} establishes
that $\P(S\ge\varepsilon_n\E[S])\to1$ for every sequence $\varepsilon_n\to0$; the repository attributes this
statement to Lennon's dissertation and says that~\cite{LP09} asks it. We have not checked that proof.

\paragraph{A related threshold.} The value $N\approx\sqrt n$, that is
$d\approx2\sqrt n/\log n$, is the threshold $d\ge\sqrt n\,(\log n)^{-\gamma}$, $\gamma<1$, of
\cite[Theorem~1.6]{Pit17} up to a power of $\log n$.

\section*{Use of an AI system}

This work was carried out by the author with extensive use of the AI system Claude (Anthropic) and his own tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue, set
the standards of verification, and required independent re-derivations, exact computations and adversarial
readings before a claim was kept. Under that direction the AI system was used to derive and check proofs, to
write the formal (Lean) proofs and the programs, to run the computations and to draft the text. The
author is responsible for the content and for any errors. The results have not yet been peer reviewed.
The code and the verification scripts are available at \url{https://github.com/tatashbar/stable-matching-second-moment}.


\begin{thebibliography}{99}

\bibitem{AKL17} I.~Ashlagi, Y.~Kanoria and J.~D.~Leshno, Unbalanced random matching markets: the
stark effect of competition, \emph{Journal of Political Economy} 125 (2017), 69--98.

\bibitem{Cow26} B.~Cowgill, \emph{Lean formalization of the Lennon--Pittel conjecture on random stable
matchings}, computer-checked proof, \texttt{github.com/bocowgill/lennon-pittel}, November 2026.

\bibitem{GS85} D.~Gale and M.~Sotomayor, Some remarks on the stable matching problem, \emph{Discrete Applied
Mathematics} 11 (1985), 223--232.

\bibitem{GI89} D.~Gusfield and R.~W.~Irving, \emph{The Stable Marriage Problem: Structure and
Algorithms}, MIT Press, 1989.

\bibitem{LP09} C.~Lennon and B.~Pittel, On the likely number of solutions for the stable marriage
problem, \emph{Combinatorics, Probability and Computing} 18 (2009), 371--421.

\bibitem{MW70} D.~G.~McVitie and L.~B.~Wilson, Stable marriage assignment for unequal sets, \emph{BIT} 10
(1970), 295--309.

\bibitem{Pit89} B.~Pittel, The average number of stable matchings, \emph{SIAM Journal on Discrete
Mathematics} 2 (1989), 530--549.

\bibitem{Pit17} B.~Pittel, On likely solutions of the stable matching problem with unequal numbers
of men and women, \emph{Mathematics of Operations Research} 44(1) (2019), 122--146 (published online 18 September 2018,
DOI 10.1287/moor.2017.0917);
arXiv:1701.08900v2 (2017). Page numbers in the text refer to the arXiv version: Lemma~1.2 and
Theorem~1.3 are on page~6, the conjecture is on page~7, and Theorem~1.6 is on page~8.

\end{thebibliography}
\end{document}